\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1.04in]{geometry}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage{aliascnt}
\usepackage{mathrsfs,microtype,enumitem}
\usepackage{xcolor,hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!45!black,citecolor=green!35!black,urlcolor=blue!55!black,
  pdftitle={Relative Exponential Fixed Parts and Functional Periods: An Exponential Nori--Ayoub Theorem},
  pdfauthor={Christopher D. Long; Antoine-Auguste Le Blanc}}
\numberwithin{equation}{section}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\newaliascnt{externalinput}{theorem}
\newtheorem{externalinput}[externalinput]{External input}
\aliascntresetthe{externalinput}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}
\usepackage[capitalize,noabbrev]{cleveref}
\crefname{externalinput}{External input}{External inputs}
\Crefname{externalinput}{External input}{External inputs}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\A}{\mathbb A}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\Ocal}{\mathcal O}
\newcommand{\Ecal}{\mathcal E}

\newcommand{\Tcal}{\mathcal T}
\newcommand{\Dcal}{\mathcal D}
\newcommand{\Ncal}{\mathcal N}
\newcommand{\Ccal}{\mathcal C}

\newcommand{\MN}{\mathsf{MN}}
\newcommand{\EM}{\mathsf{EM}_{\mathrm N}}
\newcommand{\Perv}{\mathsf{Perv}}

\newcommand{\VecCat}{\mathsf{Vec}}
\newcommand{\rat}{\operatorname{rat}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Isom}{\operatorname{Isom}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Frac}{\operatorname{Frac}}

\newcommand{\id}{\operatorname{id}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\dRB}{\mathrm{dRB}}
\newcommand{\B}{\mathrm B}
\newcommand{\lis}{\mathrm{lis}}
\newcommand{\mot}{\mathrm{mot}}
\newcommand{\diff}{\mathrm{diff}}
\newcommand{\fix}{\mathrm{fix}}

\newcommand{\pH}{{}^{p}\!H}
\newcommand{\one}{\mathbf1}
\newcommand{\DD}{\mathbb D}

\title{Relative Exponential Fixed Parts and Functional Periods:\\
An Exponential Nori--Ayoub Theorem}
\author{Christopher D. Long \and Antoine-Auguste Le Blanc\thanks{Le Blanc cryptographic author identifier: \texttt{b6048125\allowbreak{}30b3535b\allowbreak{}23d6dbb0\allowbreak{}f5abe32d\allowbreak{}1ed1a9de\allowbreak{}35fb4f7d\allowbreak{}04d62cff\allowbreak{}08ea19c8}}}
\date{November 2026}

\newcommand{\Aone}{\mathbb A^1}

\newcommand{\EMN}{\mathsf{EM}_{\mathrm N}}
\newcommand{\EMH}{\mathsf{EM}_{\mathrm H}}
\newcommand{\MHM}{\mathsf{MHM}}
\newcommand{\Hol}{\mathsf{Hol}}

\newcommand{\Fcal}{\mathcal F}

\newcommand{\gr}{\operatorname{gr}}

\newcommand{\real}{\operatorname{real}}
\newcommand{\per}{\operatorname{per}}

\newcommand{\const}{\mathrm{const}}

\begin{document}
\maketitle

\begin{center}
\small
\texttt{galizur@gmail.com}
\end{center}

\begin{abstract}
We construct a relative category of exponential Nori motives over a smooth
algebraic base and prove a relative functional-period theorem. The algebraic
realization over $k=\overline{\Q}$ is constructed through arithmetic mixed
sheaves, their constructible-heart enhancement, and universal Nori hearts.
Perverse-concentrated generators supply the tensor comparison; operation
maps and the actual absolute period normalization are retained. For a lisse relative exponential motive, algebraic
horizontal sections of its Gauss--Manin connection are induced by its
maximal constant exponential submotive.

For each finite tensor-generated subcategory of the generic relative
Kontsevich--Zagier exponential envelope and each $\lambda\in k^\times$,
we obtain, in compatible fiber coordinates, an exact sequence
\[
1\longrightarrow G_{\diff}\longrightarrow G_{\mot}
\longrightarrow G_{\const}\longrightarrow1.
\]
The proof uses the relative Fourier comparison to control rank-one Betti
constituents and the arithmetic theory of $1$-motives to lift their algebraic
connections. Over the actual field of constant exponential periods, the
relative comparison algebra is Picard--Vessiot and its analytic evaluation
is injective. The constant-field assertion is proved after comparison over
$\C(S)$, not assumed in order to obtain that comparison. Numerical relations
created by specialization and an elementary presentation of all categorical
period relations are separate questions.
\end{abstract}
\tableofcontents

\section{Introduction}

\paragraph{Revision.}
The original manuscript was dated August 2026. This November revision
retains the arithmetic realization and comparison proofs repaired in
October, records current source versions, and adds a finite presentation
and the exact Kummer degree for every cyclotomic Gamma subpacket
(\cref{cor:finite-gamma-packet}). The numerical relation problem for
the constant Gamma values remains separate.

\subsection{The functional problem}

For the arithmetic results we work over
\[
  k=\overline{\Q},
\]
and let $S$ be a smooth connected quasi-projective $k$-variety.  The exponentiated category is defined over any algebraically closed
subfield of $\C$. In this paper all algebraic realization and fixed-part
statements use $k=\overline{\Q}$ and a scale in $k^\times$; over a larger
algebraically closed ground field the same categorical statements apply
with the scale in that field. We use the $k$-linear coefficient extension
of the rational Nori categories, separately from geometric base extension.

A relative exponential period is represented schematically by a family
\[
  s\longmapsto \int_{\gamma_s} e^{-f_s}\omega_s,
\]
where the de Rham class is computed with the twisted differential
$d-df_s\wedge$ and the Betti class is a rapid-decay cycle.  Exponential periods admit compatible naive, cohomological, and motivic
descriptions \cite{CHH,FresanJossenExp}.  In families, the resulting functions
are solutions of exponential Gauss--Manin systems and admit rapid-decay integral
representations \cite{HienRoucairol,Hien}.

For ordinary periods, Nori and Ayoub prove a functional form of the
Kontsevich--Zagier period conjecture: the relative formal period algebra injects
into the corresponding analytic function field.  Equivalently, the relative
motivic comparison torsor is governed by algebraic monodromy
\cite{KontsevichZagier,AyoubPeriods,AyoubRelative,Mostaed,BakkerTsimerman}.
The aim of this paper is to establish the analogous statement for exponential
motives.

Functional and numerical relations must be distinguished.  The functional
problem concerns identities valid on a dense open of the parameter space.  The
numerical problem asks whether additional relations appear after specialization
to an algebraic point.  The latter requires separate arithmetic input and is not
addressed here.

\subsection{Main results}

Let $\MN(X)$ be the abelian category of perverse Nori motives on a
quasi-projective $k$-variety $X$ \cite{IvorraMorel,Terenzi,Tubach}.  For
\[
  \pi_X:X\times\Aone\longrightarrow X,
\]
define
\begin{equation}\label{eq:intro-EMN}
  \EMN(X)
  :=\MN(X\times\Aone)\big/\pi_X^*[1]\MN(X).
\end{equation}

\begin{theorem}[Exponentiated perverse-Nori heart]\label{thm:intro-heart}
The essential image of
\[
  \pi_X^*[1]:\MN(X)\longrightarrow\MN(X\times\Aone)
\]
is a Serre subcategory.  The quotient in \eqref{eq:intro-EMN} is the heart of
the exponentiated derived coefficient system associated with $D^b(\MN(-))$.
The derived quotient carries the six operations and the additive-convolution
tensor product. On its lisse heart we use the normalized tensor product
and fiber functor of \cref{sec:normalization}.  The
Nori-to-Hodge realization descends to an exact faithful functor
\[
  R_H^{\exp}:\EMN(X)\longrightarrow\EMH(X)
\]
compatible with these operations and with every nonzero exponential
realization.
\end{theorem}

Fix $\lambda\in k^\times$.  Let $S$ have dimension $d$, let
$a:S\to\Spec k$ be the structure morphism, and let $N\in\EMN(S)$ be
$\lambda$-lisse.  Set
\begin{equation}\label{eq:intro-fixed}
  N^{\mathrm{fix}}
  :=\im\!\left(
       a^*\,{}^p\!H^{-d}(a_*N)[d]\longrightarrow N
     \right).
\end{equation}

\begin{theorem}[Invariant exponential fixed part]\label{thm:intro-fixed}
The $\lambda$-realization of $N^{\mathrm{fix}}$ is the maximal trivial
differential submodule of $\rho_\lambda(N)$.  The object $N^{\mathrm{fix}}$ is
the maximal constant subobject of $N$.
\end{theorem}

Let $\eta=\Spec k(S)$ and let $\Tcal_{\mathrm{KZ}}(\eta)$ denote the generic
rigid Tannakian envelope generated by elementary relative
Kontsevich--Zagier exponential data.

\begin{theorem}[Relative exponential Galois exactness]
\label{thm:intro-exact}
Let $\lambda\in\overline{\Q}^{\times}$ and let $\Tcal$ be a finitely generated
rigid Tannakian subcategory of $\Tcal_{\mathrm{KZ}}(\eta)$.  Then the relative
differential Galois group is normal in the motivic Galois group, and
\[
  1\longrightarrow G_{\diff}
   \longrightarrow G_{\mot}
   \longrightarrow G_{\const}
   \longrightarrow1
\]
is exact.
The groups are taken in the compatible algebraic evaluation
fiber coordinates of \cref{sec:galois}; Betti coordinates are related by
the comparison conjugation in \cref{lem:conjugation}.
\end{theorem}

\begin{theorem}[Relative exponential Nori--Ayoub theorem]
\label{thm:intro-functional}
For the canonical realization $\lambda=1$, after the algebraic relations
among constant exponential periods have been imposed, the generic relative
formal exponential-period map of the filtered Kontsevich--Zagier Tannakian
envelope is injective.  The same statement holds for every
$\lambda\in\overline{\Q}^{\times}$.
\end{theorem}

The fixed-part theorem follows from the lowest algebraic direct image.  The proof
of \cref{thm:intro-exact} requires control of differential characters.
Sabbah's relative Fourier--nearby-cycle comparison places their Betti local
systems in the ordinary geometric-origin category; Lam--Litt then gives finite
monodromy, and Huber--W\"ustholz's theory of $1$-motives produces the required
exponential-motivic lifts.  The resulting semi-invariant subobjects yield
normality by Andr\'e's criterion, and the comparison torsor is identified with
the Picard--Vessiot torsor.

\subsection{Proof architecture and organization}

The proof is ordered so that the relative period theorem is never used to
construct its own realization functor. \Cref{sec:normalization} fixes the
kernel, lisse tensor product, and fiber conventions. In \cref{sec:heart}
we construct the algebraic realization through arithmetic mixed sheaves,
verify the enhancement and tensor comparison, fix its absolute period
normalization, and pass to the affine-line quotient. \Cref{sec:fixed} proves the algebraic fixed-part
and dense-open extension statements. \Cref{sec:fourier,sec:arithmetic}
supply geometricity and rank-one lifting; the optional split criterion
requires an actual rank-one comparison and is not used for the general
saturation argument. \Cref{sec:galois} proves Galois exactness in compatible
fiber coordinates. \Cref{sec:pv-base-change,sec:torsor} construct the
Picard--Vessiot comparison first over $\C(S)$ and then prove the exact
smaller constant field. Finally \cref{sec:KZ,sec:examples} state the generic
functional consequence and compute the cyclotomic Gamma example.

\section{Normalization conventions}\label{sec:normalization}\label{sec:background}

Put $k=\overline{\Q}\subset\C$. Let $S/k$ be smooth, connected, and
quasi-projective, of dimension $d$, and write $a:S\to\Spec k$ and
$K=k(S)$. Unless otherwise stated, $\lambda\in k^\times$. Geometric ground
field, coefficient field, de Rham field, and analytic constant field are not
silently identified: algebraic connections are defined over $k$, the
motivic categories are $k$-linear, and analytic comparison is taken after
extension to $\C$.

All six operations in this paper use sheaf-compatible perverse
normalizations. Derived functors are derived even when no $R$ or $L$ is
written. A vector bundle with connection $M$ on a smooth $d$-fold corresponds
to a perverse-normalized object, while its unshifted de Rham complex has
terms in degrees $0,\ldots,d$.

\subsection{The exponential sign}

We distinguish the holonomic heart object from the derived kernel:
\begin{equation}\label{eq:exponential-sign}
 \Ecal^f=(\Ocal_S,d-df),\qquad
 \mathscr K_\lambda=(\Ocal_{\A^1_t},d-\lambda\,dt),\qquad
 \mathscr L_\lambda=\mathscr K_\lambda[-1].
\end{equation}
In left differential-operator notation,
$\partial_t\cdot p=p'-\lambda p$ on $\mathscr K_\lambda$.
A horizontal section is $e^{\lambda t}$; the dual exponential in an
integral pairing is $e^{-\lambda t}$. Virk defines the sheaf-compatible
derived kernel by requiring $\mathscr L_\lambda[1]$ to be this heart
object \cite[\S6.6 and Proposition~6.8]{Virk}.
The shift and the sign are separate conventions, both of which matter.
At the zero graph over a point, $i_0^*\mathscr L_\lambda=k$ in degree
zero, whereas $i_0^*\mathscr K_\lambda=k[1]$. This verifies the unit and
would detect an omitted kernel shift.

Let $\mathsf Q_S$ be the exponential quotient functor, and let
$i_h:S\to S\times\A^1_t$ be the graph of $h\in\Ocal(S)$.

\begin{lemma}[Graph realization]\label{lem:graph}
The normalized graph object
\[
  \mathsf G_S(h):=\mathsf Q_S(i_{h,*}\one_S[d])
\]
realizes the connection $\Ecal^{\lambda h}$ at scale $\lambda$. In
particular, the graph potential realizing $\Ecal^f$ is $h=f/\lambda$.
\end{lemma}
\begin{proof}
Let $p:S\times\A^1\to S$ and $\mu:S\times\A^1\to\A^1$ be the
projections. The algebraic realization constructed in
\cref{thm:algebraic-exponential} tensors with
$\mu^*\mathscr L_\lambda$ and applies $p_!$. Since $p i_h=\id_S$ and
the graph is proper, projection formula reduces it to
$\one_S[d]\otimes h^*\mathscr L_\lambda$. Its connection is
$d-\lambda\,dh$. The $[-1]$ already in $\mathscr L_\lambda$ gives the
unshifted rank-one local object under pullback; the remaining $[d]$ puts
that connection in the perverse heart. There is no extra shift to remove
and no change of sign.
\end{proof}

For example, on $\A^1_s$ at scale one, the potential $s$ gives $d-ds$,
not $d+ds$. The two connections are not isomorphic over $k(s)$: a rational
gauge between them would have logarithmic derivative $2$ or $-2$, whereas
a rational logarithmic derivative tends to zero at infinity.

\subsection{The lisse tensor normalization}

Write $\star$ for the derived additive convolution over $S$, including the
ordinary derived tensor product in the base direction. Its derived unit is
$\one_S^{\exp}:=\mathsf Q_S(i_{0,*}\one_S)$. For perverse-lisse objects put
\begin{equation}\label{eq:lisse-tensor}
  N\otimes_{\lis}M=(N\star M)[-d],\qquad
  \one_{S,\lis}=\one_S^{\exp}[d].
\end{equation}
The associativity, symmetry, and unit constraints are transported from the
unshifted lisse normalization by $N\mapsto N[-d]$ and its inverse.
This transport is part of the definition; the symmetry is not an
unadjusted restriction of the derived Koszul symmetry.

Fix a direction at infinity for the absolute Betti functor. For the
pairing with $e^{-\lambda t}$ choose the ray with
$\theta=-\arg\lambda$, or transport an equivalent choice consistently.
In this paper $\Psi_\infty$ denotes this chosen directional functor
$\Psi_{e^{i\theta}\infty}$, not a direction-free canonical fiber; see
\cite[Definition~3.5 and Theorem~3.6]{Snodgrass}.

\begin{lemma}[The rational directional fiber]\label{lem:rational-directional-fiber}
In the absolute vanishing-cohomology presentation, the directional fiber
has a rational form. For a rational object written $F[1]$, put
\[
 \Psi_{\theta,\Q}(F[1])
   =\varinjlim_{r\to+\infty}\Gamma(e^{i\theta}S_r,F),
 \qquad S_r=\{z\in\C:\operatorname{Re}z>r\}.
\]
Its extension to $\C$ is the directional functor of
\cite[Definition~3.5 and Theorem~3.6]{Snodgrass}. On the rigid
convolution category used here it is an exact faithful tensor fiber
functor over $\Q$; coefficient extension gives the $k$-valued fiber.
\end{lemma}
\begin{proof}
For the positive-real direction this is the rational nearby fiber of
\cite[Definition~2.3.5 and Proposition~2.3.7]{FresanJossenExp}.
The convolution tensor structure and the fiber-functor assertion are
\cite[Theorems~2.4.11 and~2.8.1]{FresanJossenExp}, respectively.
That source uses closed half-planes. For sufficiently large $r$, open
and closed half-planes give the same sections of the local system away
from the finite singular set, hence the same limiting fiber.

Let $r_\theta(z)=e^{i\theta}z$. Pullback by this homeomorphism is a
tensor autoequivalence of the rational topological convolution category:
it commutes with addition and fixes the origin. Since
$\Psi_{\theta,\Q}=\Psi_{0,\Q}\circ r_\theta^*$, the assertion follows
in every direction. This is a topological transport, not a motivic
pullback over $k$. The eventual section spaces also commute with
coefficient extension, giving the stated $k$- and $\C$-valued fibers.
For geometric exponential data the rational fiber identifies naturally
with rational rapid-decay cohomology by
\cite[Corollary~3.2.3]{FresanJossenExp}, with the direction transported
as above. No rational structure on an arbitrary irregular connection
is obtained by choosing complex horizontal generators.
\end{proof}

\begin{proposition}[Normalized tensor and fiber]\label{prop:normalization}\label{prop:absolute-rd-input}
On the lisse subcategory the operations in \eqref{eq:lisse-tensor} realize
ordinary tensor products of connections. For an algebraic point $s\in S(k)$,
the normalized absolute restriction is $i_s^*N[-d]$. Its absolute
rapid-decay Betti fiber, in cohomological variance, is
\begin{equation}\label{eq:betti-fiber}
  \omega_{\B,s}(N)
  =\Psi_\infty\bigl(\rat^{\exp}(i_s^*N[-d])\bigr).
  \quad\text{Here }\Psi_\infty=\Psi_{\theta,\Q}\otimes_\Q k.
\end{equation}
In any strictly full rigid subquotient-closed lisse tensor subcategory this
is an exact tensor fiber functor. In homological notation one must dualize
consistently, rather than identify homology with cohomology.
\end{proposition}
\begin{proof}
For two connections, the sheaf-compatible derived tensor of their
perverse-normalized objects is their usual tensor connection shifted by
$d$. Shifting back by $[-d]$ therefore gives the usual tensor connection
in the heart. Realization compatibility with derived convolution gives the
first assertion, and reflection of the heart by exact faithful realization
gives lisseness of the result. The same calculation for the unit gives
$\one_{S,\lis}$.

A constant perverse-lisse object is $a^*C[d]$, and
$i_s^*a^*C[d][-d]=C$. For a general lisse object, normalized restriction
is the vector-space fiber of its connection, hence is in degree zero.
Exact faithful realization reflects that concentration, and the usual
fiber functor on connections is exact. Tensor compatibility follows by
applying $i_s^*[-d]$ to \eqref{eq:lisse-tensor}.
Finally \cref{lem:rational-directional-fiber} supplies the exact faithful
tensor functor and its rational rapid-decay identification. The absolute
de Rham--rapid-decay comparison is the one used in
\cref{prop:relative-Betti-interface}.
\end{proof}

\begin{remark}[Fixed-scale duality]\label{rem:duality}
If $\epsilon(s,t)=(s,-t)$, then
$\rho_\lambda\epsilon^*=\rho_{-\lambda}$. Virk's actual duality formula is
\[
  \DD\rho_\lambda=\rho_{-\lambda}\DD,
\]
not same-scale commutation \cite[Theorem~6.13]{Virk}. On the rigid lisse
subcategory the usual expression for normalized tensor dual is
$\epsilon^*\DD N(-d)$: the Tate twist removes the smooth-base orientation
twist. Evaluation and coevaluation are understood in the transported
normalization. In particular the tensor inverse of $\mathsf G_S(h)$ is
$\mathsf G_S(-h)$; this follows directly from graph addition and does not
rely on a bare Verdier-duality assertion. We do not infer that every
object of the entire perverse heart is rigid.
\end{remark}

\section{The coefficient system and the affine-line quotient}\label{sec:heart}\label{sec:Nori-heart}

\begin{externalinput}[Ordinary Nori structure]\label{input:ordinary}
We use the rational perverse-Nori categories of Ivorra--Morel, their
six operations and tensor structure, and their exact faithful perverse
Betti realization \cite{IvorraMorel,Terenzi,Tubach}. Write
\[
 \mathsf{DM}_c(X)=\mathsf{DM}_{\mathrm{et},c}(X,\Q),\qquad
 \mathsf{DN}(X)=\operatorname{Ind}D^b(\MN_\Q(X)).
\]
Tubach constructs the operation-compatible enhanced realization
$\mathsf{Nor}_X^*:\mathsf{DM}_c(X)\to D^b(\MN_\Q(X))$;
its zeroth perverse cohomology is the universal homological functor
$H_X$ defining the Nori heart. These are Theorem~4.5 and
Corollary~4.20 of \cite{Tubach}. All Tubach pinpoints in this paper
use arXiv~v4 numbering; the published numbering differs.

We also use the ordinary structural presentation
\begin{equation}\label{eq:nori-module-model}
 \mathsf{DN}(X)\simeq
 \operatorname{Mod}_{\mathscr N_X}(\mathsf{DM}_{\mathrm{et}}(X,\Q)),
 \qquad \mathscr N_X=a_X^*\mathscr N_k,
\end{equation}
where $\mathscr N_k=\mathsf{Nor}_{k,*}\one$. The algebra pullback
and module presentation are Lemma~4.12, Corollary~4.14, and
Proposition~4.16 of \cite{Tubach}; compact generation by smooth
geometric motives is Corollary~4.19. We use this for ordinary
structural and generation arguments, not to construct the algebraic
realization by an unproved de Rham augmentation.
\end{externalinput}

\subsection{Arithmetic mixed sheaves and their differential-module component}

Throughout this construction $k=\overline\Q\subset\C$ with its fixed
embedding, and coefficients are rational until the last paragraph of
\cref{thm:algebraic-interface}. Put
\[
 \mathcal H_k(X)=\MHM(X/k),\qquad
 D_k(X)=D^b(\mathcal H_k(X)).
\]
Here $\MHM(X/k)$ means Saito's category in \S1.8(ii) of
\cite{SaitoMixed}: a mixed Hodge module on $X_\C$ together with a
model over $k$ of its weight-filtered, Hodge-filtered algebraic
$D$-module. The polarizations on the weight gradeds are also defined
on that model. This is additional structure carried by the object and
its morphisms, not an objectwise choice of descent after realization.
There are exact faithful heart functors
\[
 q_X:\mathcal H_k(X)\longrightarrow\Perv(X(\C),\Q),\qquad
 d_X:\mathcal H_k(X)\longrightarrow\Hol_{\mathrm{reg}}(X/k).
\]
Their complex de Rham--Betti comparison is part of the object. For
singular varieties the differential-module notation uses local smooth
ambient varieties and Kashiwara equivalence. Derived functors use the
sheaf-compatible normalization fixed in \cref{sec:normalization}.

\begin{externalinput}[Saito's arithmetic mixed-sheaf formalism]
\label{input:arithmetic-mixed-sheaves}
The category just described is a theory of mixed sheaves in the sense of
\cite[\S\S1.1--1.8(ii)]{SaitoMixed}, extended to separated varieties
by Proposition~6.15 there. The derived operations, adjunction,
composition, base-change, external-product and duality maps are the
constructions of \S\S2--4; ordinary nearby and vanishing cycles are
constructed in \S5. They are compatible with $q_X$. This is a
triangulated mixed-sheaf input. Its enhancement and the verification
for its algebraic differential-module component are supplied below,
not attributed verbatim to Saito or to Tubach's complex-Hodge theorem.
\end{externalinput}

\begin{lemma}[The algebraic differential-module component]
\label{lem:arithmetic-D-operations}
The derived functors $d_X$ carry Saito's operations and their structural
maps to the corresponding algebraic differential-module operations
over $k$, including the ordinary geometric cycle maps. These
identifications retain the actual complex comparison.
\end{lemma}
\begin{proof}
Use the defining filtered modules, before forgetting their filtrations.
For a closed immersion the direct image is computed by the transfer
bimodule; for a smooth projection the direct image is the relative de
Rham complex, equivalently its Spencer resolution. Smooth pullback and
external product are the corresponding algebraic pullback and tensor
complexes. Their restriction, trace and product maps are defined over
$k$. For an open immersion with locally principal complement, the
filtered localization is defined with the algebraic $V$-filtration.
Saito's remark following \S1.8 explains that this filtration and its
intersection with the Hodge filtration commute with faithful scalar
extension to $\C$. Forgetting the filtrations therefore gives the usual
algebraic localization and its maps.

These are the primitive constructions used in Saito's \S\S2--4.
Finite affine Cech complexes, resolutions and their common refinements
assemble general direct images and restrictions from them. On forgetting
the filtrations these are the same complexes and the same refinement
maps used for algebraic differential modules. Duality is the algebraic
dual transfer construction; it gives the exceptional operations.
Consequently the adjunction units and counits, composition maps,
projection maps and base-change maps are identified before passing to
cohomology. The comparison with Betti complexes is the comparison of
these constructions, including their trace normalization, not a newly
chosen isomorphism between their outputs.

The same observation applies to the $V$-filtration construction of
ordinary cycles and its canonical and variation maps. Equivalently,
unipotent cycles can be obtained from the stabilized logarithmic gluing
diagrams of $j_!,j_*$ and the nilpotent logarithm objects. All these
objects and maps have their algebraic models over $k$. We shall only
use the other eigenparts for geometric, hence quasi-unipotent, input;
finite Kummer pullbacks and projectors supply those parts. No assertion
about arbitrary irregular moderate cycles follows from this lemma.
\end{proof}

\begin{proposition}[Transfer of the constructible-heart enhancement]
\label{prop:arithmetic-enhancement}
The categories $D_k(X)$ admit the constructible-heart enhancement and
form, after Ind-completion, a cocomplete coefficient system. Their
rational forgetful functors form an enhanced comparison with Betti
complexes. There is a symmetric monoidal realization
\[
 \operatorname{Hdg}_{k,X}^*:\mathsf{DM}_c(X)\longrightarrow D_k(X)
\]
compatible with the constructible six operations and their maps, with
$q_X\operatorname{Hdg}_{k,X}^*\simeq B_X$, the geometric Betti
realization. Its differential-module component computes geometric
algebraic de Rham complexes over $k$.
\end{proposition}
\begin{proof}
We verify the applicability of Tubach's construction rather than assuming
that an arbitrary triangulated formalism is already enhanced.

\emph{Triangulated hypotheses.}
Saito's adjunction, composition, base-change and external-product
constructions give the rational symmetric monoidal stable homotopy
$2$-functor used in the hypothesis of \cite[\S2]{Tubach}.
Here smooth purity for a smooth morphism of relative dimension $r$
identifies $f^!$ with $f^*(r)[2r]$; hence
$f_\sharp=f_!(r)[2r]$ is the left adjoint of $f^*$.
The localization triangles, smooth base change and their compatibility
with products are Saito's actual maps. The affine-line unit and the
projective-line trace are those of the constant mixed sheaf. Under $q$
they are the usual homotopy-invariance and Tate-purity maps; conservativity
therefore verifies the required invariance and stability. This uses
existing maps, not an inference that a conservative functor creates them.

\emph{Constructible hearts.}
The perverse $t$-structure and $q$ satisfy Tubach's stated hypotheses.
The constructible $t$-structure is obtained by the stratumwise perverse
shifts and gluing; $q$ is exact and conservative for it as well.
At a point, $D_k(k)$ is by definition the bounded derived category of
its heart. The ingredients of the effacement argument in Tubach's
\S2 are unchanged: affine vanishing is reflected by $q$; localization
and the affine-line projection are available with their adjunctions;
and objects are lisse on a finite stratification. On a smooth lisse
stratum their normalized tensor dual is given by the algebraic dual
connection and the dual variation. The actual evaluation and
coevaluation maps are isomorphisms where required because $q$ detects
this. Thus the lisse objects used in the argument are dualizable.
The induction on strata and the affine-space effacement in \S\S2.1--2.3
use precisely these facts and the point case, not an equivalence of the
point category with complex mixed Hodge structures. They give
\begin{equation}\label{eq:arithmetic-constructible-heart}
 D^b(\mathcal H_{k,\mathrm{ct}}(X))\simeq D_k(X)
\end{equation}
by the proof of \cite[Corollary~2.19]{Tubach}.

\emph{Enhancement and comparison.}
Pullbacks and tensor products on $\mathcal H_{k,\mathrm{ct}}$ are
exact, since their Betti counterparts are exact and $q$ reflects
cohomological concentration. Their composition, symmetry, unit and
associativity constraints are the mixed-sheaf constraints. Apply
\cite[Theorem~3.3 and Proposition~3.5]{Tubach} to this diagram of
abelian categories and exact functors, and then use
\eqref{eq:arithmetic-constructible-heart}. This constructs the enhanced
pullback and tensor diagram. Closed direct image, shifted smooth pullback
and Verdier duality have their exact perverse-heart descriptions and
therefore their derived enhancements. Adjoints and the factorization of
morphisms give the remaining operations, as in \S3.2 of that paper.
Applying the same construction to $q$ gives its enhanced comparison;
the exchange maps become the Betti exchange maps and hence are
isomorphisms. Coherence here comes from the exact-heart diagram and
adjunction mates. It is not deduced from faithfulness on a derived
category, which is not asserted.

\emph{Descent.}
The proof of \cite[Theorem~3.24]{Tubach} applies with $q$ as conservative
realization. In that proof one first works in a bounded constructible
amplitude. The mapping-space truncation in that bounded range reduces
the limits needed in the hypercover argument to finite stages; these
exist in the derived categories and are respected by the exact
realization. Conservativity and Betti descent identify the descent
maps. One then passes through bounded amplitudes; localization and
proper base change give the stated descent. We do not interchange
Ind-completion with an arbitrary infinite limit. All the operations,
$t$-structures and boundedness statements used here were supplied above.

\emph{Motivic factorization.}
These checks give the coefficient system required in
\cite[Definitions~7.5, 7.7 and Theorem~7.14]{DrewGallauer}.
Initiality supplies the map from stable motivic homotopy theory.
Rationalization and the plus/etale factorization are those in the proof
of \cite[Theorem~4.5 and Lemma~4.7]{Tubach}: the rational minus part
vanishes (our $k$ already contains a square root of $-1$), and etale
descent supplies the etale factor. This gives
$\operatorname{Hdg}_k^*$ and its Betti comparison.
Compatibility with all six operations on constructibles is a separate
step: restrict to the geometric image and apply the constructible
premotivic comparison argument in the proof of Tubach's Theorem~4.5.
The target is separated by descent and generated there by Tate-twisted
smooth images; the source has absolute purity and invertible Tate
objects. These are the hypotheses used by that argument to identify the
direct-image and exceptional exchange maps. Initiality alone is not
being used to assert compatibility with every right adjoint.
Finally \cref{lem:arithmetic-D-operations} identifies the resulting
geometric complexes and their comparison over $k$.
\end{proof}

\subsection{Universal hearts and the tensor comparison}

\begin{lemma}[The arithmetic realization on Nori hearts]
\label{lem:arithmetic-heart}
There is an exact faithful functor
\[
 F_X:\MN_\Q(X)\longrightarrow\mathcal H_k(X),\qquad
 F_XH_X\simeq\pH^0\operatorname{Hdg}_{k,X}^*,\qquad
 q_XF_X\simeq\rat_X.
\]
Its comparisons are those induced by the universal abelian factorization.
\end{lemma}
\begin{proof}
Set $\beta_X=\pH^0B_X$ and
$h_X=\pH^0\operatorname{Hdg}_{k,X}^*$. On the universal abelian
envelope of the homological diagram $\mathsf{DM}_c(X)$ these extend
to exact functors $\overline\beta_X$ and $\overline h_X$.
The natural equality $q_X\overline h_X\simeq\overline\beta_X$ and
exact faithfulness of $q_X$ imply equality of their Serre kernels.
Consequently $\overline h_X$ descends through the quotient defining
$\MN_\Q(X)$, giving $F_X$. The displayed Betti comparison proves
faithfulness. This is a statement about the kernel on the abelian
envelope, not just zero objects of the original triangulated diagram.

We use functoriality of this construction for compatible exact morphisms
of representations and their transformations, including the opposite
categories for contravariant functors; see
\cite[\S\S2--3]{TerenziFunctoriality}. In several variables the relevant
version requires a functor exact in each variable, as in Propositions~4.3
and~4.6 there. No lifting statement for an arbitrary biadditive functor
is needed.
\end{proof}

\begin{lemma}[External products via perverse-concentrated generators]
\label{lem:perverse-tensor-lift}
The functors $F_X$ have natural external-product comparisons
\[
 F_X(M)\boxtimes F_Y(N)\simeq F_{X\times Y}(M\boxtimes N),
\]
compatible with Betti realization and with associativity and symmetry.
\end{lemma}
\begin{proof}
Use the full additive subcategory
\[
 \mathcal D^0(X)=\{A\in\mathsf{DM}_c(X):B_X(A)\in\Perv(X(\C),\Q)\}.
\]
By \cite[Theorem~1.12]{Terenzi}, the universal abelian factorization of
$B_X|_{\mathcal D^0(X)}$ is equivalent to $\MN_\Q(X)$. On this
subcategory $\operatorname{Hdg}_{k,X}^*(A)$ lies in the perverse heart,
since its Betti realization does and $q_X$ is exact conservative.
Moreover $\mathcal D^0(X)\boxtimes\mathcal D^0(Y)\subset
\mathcal D^0(X\times Y)$, by exactness of external product on
perverse sheaves. Thus the actual geometric tensor comparison is a
comparison inside the hearts on these diagrams.

For completeness one can first form the universal abelian factorization
of the heart-valued Hodge diagram. Its Serre kernel equals that of its
Betti composite by faithfulness of $q$, just as in
\cref{lem:arithmetic-heart}. The external product is exact separately
on the target hearts. The multi-exact universal lifting of
\cite[Proposition~4.3, Corollary~4.5 and Proposition~4.6]{TerenziFunctoriality}
therefore lifts this product and its comparison. Transporting along the
equal-kernel equivalence and Terenzi's equivalence gives the displayed
map. Naturality and the associativity and symmetry diagrams are preserved
by that lifting. Equivalently the resulting equalities can be checked by
the faithful Betti functor on the abelian target hearts.
\end{proof}

\begin{remark}[Why the concentrated presentation matters]
For arbitrary complexes one cannot replace
$\pH^0(A\boxtimes B)$ by $\pH^0(A)\boxtimes\pH^0(B)$.
Already at a point, $A=\Q[1]$ and $B=\Q[-1]$ have zero zeroth
cohomology, whereas $H^0(A\otimes B)=\Q$. The preceding proof
uses perverse-concentrated generators before applying the multi-exact
universal property; it does not treat external product as a unary
$t$-exact operation on arbitrary complexes.
\end{remark}

\subsection{Operation maps, enhancement, and absolute normalization}

\begin{proposition}[Arithmetic Nori realization and its operations]
\label{prop:arithmetic-Nori-operations}
The derived functors $R_{H,k,X}=D^b(F_X)$ assemble into a symmetric
monoidal enhanced realization, compatible with the six operations,
ordinary geometric nearby and vanishing cycles, and their maps.
They satisfy
\[
 q_XR_{H,k,X}\simeq R_{B,X},\qquad
 R_{H,k,X}\mathsf{Nor}_X^*\simeq\operatorname{Hdg}_{k,X}^*.
\]
After forgetting the model over $k$, they agree with the established
Nori-to-Hodge realization and its comparison.
\end{proposition}
\begin{proof}
We first construct the comparison maps, and then verify their enhanced
coherence. For a closed immersion $i$, a smooth morphism $g$ of relative
dimension $r$, or Verdier duality, use respectively $i_*$, $g^*[r]$, or
$\DD$. These are exact on the perverse hearts, with the contravariant
interpretation for duality. Denote one of them by $h$. Tubach's
$\mathsf{Nor}^*$ commutes with the derived operation, so
\[
 h_NH_X\simeq H_Yh_{\mathsf{DM}}.
\]
The corresponding geometric identity for $\operatorname{Hdg}_k^*$
gives a comparison of the compatible exact representations
\[
 F_Yh_NH_X\simeq h_HF_XH_X.
\]
The universal functoriality used in \cref{lem:arithmetic-heart} lifts
it to $F_Yh_N\simeq h_HF_X$. The lifted comparison is the Betti one
under $q$. Deriving the exact functors gives the corresponding
comparison of enhanced derived functors. The external product is
handled separately by \cref{lem:perverse-tensor-lift}, not by this
unary argument.

For a functor whose comparison has been constructed, form the
adjunction mate for its left or right adjoint. Under the enhanced Betti
comparison it is exactly the Betti mate, which is an isomorphism.
Conservativity of $q$ therefore makes the constructed mate an
isomorphism. In particular this gives $i^*$ from $i_*$, and general
pullback by factoring a quasi-projective morphism as a closed immersion
followed by a smooth morphism. It then gives $f_*$ and smooth
$f_\sharp$ from pullback. Duality gives $f_!,f^!$. The internal tensor
comparison is the diagonal pullback of the external one, and internal
Hom follows by its adjunction. The unit comparison at a point is the
one on the geometric unit in the universal diagram; pullback gives it
on every base. These constructions identify actual adjunction and
exchange maps, not just the isomorphism classes of their values.

For the coherence argument restrict $R_{H,k,X}$ to constructible
hearts. The Betti comparison shows that this restriction is exact and
that the pullback and tensor comparisons just obtained are comparisons
of exact heart functors. All composition, associativity, symmetry and
unit diagrams there commute: the exact conservative realization to
constructible sheaves is faithful on the heart and identifies the
diagrams with the Betti diagrams. Applying
\cite[Theorem~3.3 and Proposition~3.5]{Tubach} to the entire diagram
gives its symmetric monoidal enhanced natural transformation. Under
the constructible-heart derived equivalences it is the preceding
$D^b(F_X)$, since both are derived from the same exact-heart functor.
Adjunction mates supply the enhanced operation coherences. No equality
of arbitrary derived morphisms is inferred from conservativity alone.

The composite $R_{H,k}\mathsf{Nor}^*$ is now a morphism of coefficient
systems. The same uniqueness used in the proof of
\cite[Corollary~4.8]{Tubach}, applied to the target constructed in
\cref{prop:arithmetic-enhancement}, identifies it with
$\operatorname{Hdg}_k^*$. This is an identification with Tubach's
universal realization, not an assumed identification with a separately
constructed cellular functor. Forgetting the arithmetic model and using
the universal heart diagrams similarly recovers the established
Nori-to-Hodge realization.

Finally, use the actual logarithmic gluing construction of unipotent
cycles in \cite[\S3.5, Corollary~3.14]{IvorraMorel} and
\cite[\S5]{SaitoMixed}. The logarithm objects on $\Gm$, their nilpotent
endomorphisms, and their restriction and trace maps are geometric
over $k$. The realization carries them to the corresponding logarithmic
connections. It commutes with $j_!,j_*$, their comparison, and the
finite stabilized kernels and cokernels defining cycles; hence also
with the canonical and variation maps. For the geometric input needed
here, monodromy is quasi-unipotent. Tensoring with finite Kummer
objects and taking character projectors reduces every other eigenpart
to the unipotent part. These projectors are treated over finite
coefficient extensions before extending coefficients to $k$. This proves
the cycle assertion in its stated geometric scope.
\end{proof}

\begin{lemma}[The actual absolute de Rham comparison]
\label{lem:absolute-dR-comparison}
At $\Spec k$, the functor $d_kR_{H,k,k}$ is the usual absolute Nori
de Rham realization. Its comparison with the Betti fiber is the
geometric integration comparison, including the product and Tate
normalizations.
\end{lemma}
\begin{proof}
The absolute perverse-Nori heart is the usual category of Nori motives;
we use the good-pair presentation recalled in
\cite[\S1.2]{Tubach}. For a geometric pair, apply its relative
localization triangle and absolute direct image to the constant object.
By \cref{prop:arithmetic-enhancement,lem:arithmetic-D-operations}, the
differential-module component is its algebraic relative de Rham complex,
and the rational component is its relative Betti complex.

To identify the comparison also for a possibly singular good pair
$(X,Y)$, compute these relative complexes on compatible smooth proper
hypercovers $Y_\bullet\to X_\bullet$, using total complexes and the
relative cone. On the smooth terms the comparison is the algebraic de
Rham integration map; the smooth comparison and its integration
normalization are \cite[Lemma~5.5.1 and Theorem~5.3.3]{HuberMullerStach}.
Proper cohomological descent and common refinements identify the
resulting relative map with the period isomorphism for arbitrary pairs
\cite[Definition~5.5.4 and Lemma~5.5.5]{HuberMullerStach}.
The localization and direct-image maps used above are the same maps on
these geometric complexes, so this identifies their comparison, not
just their cohomology spaces. It also retains compatibility with maps
of pairs, products, and the relative long exact sequences. For a good
pair, take its single designated cohomology group. This gives precisely
the usual de Rham realization of that Nori generator.

Morphisms of pairs, connecting maps for triples, products, and the Tate
map are the maps of these relative complexes. The realization already
commutes with those operations and maps, so the identifications just
obtained are compatible with the entire good-pair diagram, not only
with its vector spaces. In cohomological variance the Tate period is
$2\pi i$; in the dual homological presentation use the dual comparison
on both sides. The universal abelian factorization extends the
identification and its comparison to all absolute Nori objects and
morphisms. More explicitly, the multiplicative universal property of
\cite[Theorem~8.1.9]{HuberMullerStach} extends this specified period
comparison, and Example~8.1.10 there applies it to algebraic de Rham
cohomology. Together with the multi-exact product construction, this
identifies the tensor normalization as well. Thus the absolute
comparison is the specified one.
This argument identifies heart realizations from their geometric
presentation; it does not require an enhanced comparison between the
cellular and universal constructions of $\mathsf{Nor}^*$.
\end{proof}

\begin{theorem}[Algebraic realization and comparison interface]
\label{thm:algebraic-interface}
For every quasi-projective $X/k$ set
\begin{equation}\label{eq:relative-algebraic-realization}
 R_{\dR,X}=d_XR_{H,k,X}:D^b(\MN_\Q(X))
       \longrightarrow D^b_{\mathrm{reg,hol}}(X/k).
\end{equation}
This realization has the following properties on constructible objects.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.5em]
\item It is symmetric monoidal and compatible with the six operations
and their adjunction, projection and base-change maps. Its composite
with $\mathsf{Nor}_X^*$ is the geometric algebraic de Rham realization.
\item After $k\hookrightarrow\C$, regular Riemann--Hilbert identifies
it naturally with complexified Betti realization. Its complex algebraic
$D$-module is the underlying module of the established Nori-to-Hodge
realization, with the actual comparison.
\item It is $t$-exact for the perverse and holonomic hearts and exact
faithful on those hearts. It commutes with ordinary geometric nearby
and vanishing cycles and their canonical and variation maps.
\item Its absolute restriction is the usual de Rham fiber $d_k$, with
the actual absolute comparison and its tensor and Tate normalizations.
\end{enumerate}
The same conclusions hold after the $k$-linear coefficient extension
of the rational Nori category, separately from geometric base extension.
\end{theorem}
\begin{proof}
Compose \cref{prop:arithmetic-Nori-operations} with
\cref{lem:arithmetic-D-operations}. The complex comparison is part of
Saito's arithmetic object, and is natural for the constructed operations.
Exactness of the two heart functors gives $t$-exactness. If the algebraic
realization of a heart object vanishes, its complex Betti realization
vanishes, hence the object vanishes. Applying zero-object detection to
images of morphisms proves faithfulness. Bounded cohomology then gives
derived conservativity. The absolute statement is
\cref{lem:absolute-dR-comparison}.

For a finite coefficient field $E/\Q$ inside $k$, first realize the
rational object with its $E$-action, and then take the summand for the
specified embedding in $E\otimes_\Q k$. Separability makes this
projector exact. Finite diagrams in the $k$-linear coefficient extension
are defined over some such $E$, followed by idempotent completion.
The realizations, tensor comparisons and operation maps commute with
these projectors. Their filtered union gives the stated coefficient
extension; no geometric extension to $\C$ is being confused with it.
\end{proof}

\begin{remark}[Scope of the construction]\label{rem:interface-discharge}
The construction passes through arithmetic mixed sheaves, their
constructible-heart enhancement, and the universal Nori heart. It does
not assume a coefficient system of all algebraic $D$-modules over $k$,
nor obtain a de Rham augmentation from an unproved comparison of two
enhanced Nori functors. The ordinary module presentation
\eqref{eq:nori-module-model} remains available but is not an input to
\eqref{eq:relative-algebraic-realization}. Cellular constructions
\cite{ChoudhuryGallauer,Harrer} are complementary approaches; no
comparison of their enhanced functors is used here. The absolute normalization is
proved separately because an abstract fiber-functor comparison alone
would not identify the period functions used later. The transfer of
Saito's arithmetic theory through Tubach's method is the proposition
proved above, not a claim that Tubach stated this arithmetic version.
\end{remark}

\subsection{The affine-line quotient}

Fix $X$ and $\pi:X\times\A^1\to X$. Let
$\mathcal A_X=\MN(X)$ and
$\Ccal_X=\pi^*[1]\mathcal A_X\subset\mathcal A_{X\times\A^1}$.

\begin{lemma}[Derived affine-line full faithfulness]\label{lem:affine-ff}
The adjunction unit $\id\to R\pi_*\pi^*$ is an isomorphism. In particular
$\pi^*$ is fully faithful on the derived categories, in all degrees.
\end{lemma}
\begin{proof}
Under Betti realization the unit is the usual pullback--pushforward unit
for the product with the contractible complex affine line, and is an
isomorphism. The cone has zero derived Betti realization; conservativity
makes the cone zero. Adjunction now gives
\[
 \Hom(\pi^*A,\pi^*B[n])=\Hom(A,B[n])
\]
for every $n$. This is an assertion about the actual adjunction unit, not
merely an unspecified equivalence of objects.
\end{proof}

\begin{lemma}[Reflection of pulled-back heart objects]\label{lem:ordinary-reflection}\label{lem:constant-reflection}
If $A\in\mathcal A_{X\times\A^1}$ and
$\rat(A)\simeq\pi^*L[1]$ for a perverse sheaf $L$ on $X$, then
$A\simeq\pi^*B[1]$, where $B=\pH^{-1}(R\pi_*A)$.
\end{lemma}
\begin{proof}
The Betti realization of $R\pi_*A$ is $L[1]$. Its other perverse
cohomology groups vanish, and exact faithfulness reflects their vanishing.
Thus $R\pi_*A\simeq B[1]$. The counit
$\pi^*B[1]\to A$ realizes as an isomorphism. Its cone is zero by
conservativity.
\end{proof}

\begin{proposition}[Serre closure and the derived essential image]\label{prop:serre-derived}\label{lem:derived-constant}\label{prop:Serre}
The subcategory $\Ccal_X$ is Serre. The essential image of derived
$\pi^*$ consists precisely of the bounded complexes whose perverse
cohomology belongs to $\Ccal_X$. It is thick and stable under perverse
truncations.
\end{proposition}
\begin{proof}
Smooth pullback with connected fibers has subquotient-closed image on
perverse sheaves, by BBD, Corollaire~4.2.6.2. Exact Betti realization and
\cref{lem:ordinary-reflection} give subquotient closure in the Nori heart.

For extension closure, an extension of $\pi^*B[1]$ by $\pi^*A[1]$ is
represented by a connecting morphism
$\pi^*B[1]\to\pi^*A[2]$. By \cref{lem:affine-ff} this is the pullback
of a morphism $B\to A[1]$. Its extension triangle is a pullback triangle,
and $\pi^*[1]$ is $t$-exact; hence the middle heart object belongs to
$\Ccal_X$. This proves the Serre property using the special affine-line
adjunction, not a claim about arbitrary connected smooth fibers.

The pullback of a bounded complex has cohomology in $\Ccal_X$, up to the
fixed shift. Conversely, induct on the number of nonzero perverse
cohomology objects of a complex $K$. A single-cohomology object is in the
image. In a truncation triangle, the two shorter objects are in the image
by induction. Derived full faithfulness lifts the connecting morphism, so
its cone is again a pullback. This proves the essential-image description.
It also gives truncation stability. A summand is in the image because its
cohomology is a summand of the pulled-back cohomology, hence belongs to the
Serre subcategory. Thus the image is thick.
\end{proof}

\begin{remark}[Two invalid general principles are not used]
The pullback image for $\Gm\to\Spec k$ is not extension-closed: the
connection $d-\left(\begin{smallmatrix}0&1\\0&0\end{smallmatrix}\right)
dx/x$ is a nonconstant extension of two trivial connections. Likewise a
Serre inclusion need not induce a fully faithful bounded derived functor.
The proof above uses derived affine-line full faithfulness before
truncation induction. It agrees with the division of responsibilities in
\cite[Proposition~7.2 and \S7.3]{Virk}.
\end{remark}

\begin{definition}[Relative exponential Nori heart]\label{def:EMN}
Put $\EM(X)=\MN(X\times\A^1)/\pi_X^*[1]\MN(X)$.
The quotient heart and its realizations are constructed below.
\end{definition}

\begin{theorem}[The quotient heart and faithful realization]\label{thm:quotient}\label{thm:heart-full}
The Verdier quotient
\[
 D^b(\mathcal A_{X\times\A^1})/\pi^*D^b(\mathcal A_X)
\]
has the induced bounded $t$-structure with heart
$\EM(X)=\mathcal A_{X\times\A^1}/\Ccal_X$.
Exponentiation supplies the derived six operations and derived convolution.
Hodge realization descends to an exact faithful functor on the quotient
heart. Composing with nonzero exponential realization gives an exact
faithful $\rho_\lambda$, which reflects the bounded $t$-structure.
\end{theorem}
\begin{proof}
By \cref{prop:serre-derived}, the localization subcategory is stable under
truncations. The localization theorem for $t$-structures identifies the
heart with the indicated Serre quotient. The derived operations are those
of exponentiation \cite{GallauerPepin}; this statement does not claim
that all six operations are exact on every heart.

The Hodge functor maps the constant Serre subcategory into the corresponding
Hodge subcategory. It thus induces an exact quotient functor. If a quotient
object has zero Hodge image, any heart representative has Hodge realization
pulled back from $X$, hence Betti realization pulled back from $X$.
\Cref{lem:ordinary-reflection} puts the representative in $\Ccal_X$.
The induced exact functor therefore detects zero objects, and is faithful:
apply detection to the image of any morphism it kills. This argument does
not require an arbitrary quotient morphism to lift to a morphism between
particular chosen representatives.

Virk's Theorems~7.5--7.6 give exactness and faithfulness of nonzero
realization on the exponential Hodge heart. Composition gives the same for
$\rho_\lambda$. Finally
$\rho_\lambda(\pH^iK)=H^i(\rho_\lambda K)$, so exact faithfulness detects
all cohomology vanishings and reflects the bounded $t$-structure.
\end{proof}

\begin{remark}[Absolute exponential presentation]\label{rem:absolute-FJ}
At $X=\Spec k$, the vanishing-global-cohomology presentation of the
exponential quotient gives the potential-line model used in the absolute
exponential literature \cite{Virk,FresanJossenExp}. The comparison needed
here is constructed below on representatives and their quotient morphisms;
no equivalence between two entire absolute motivic categories is used as
an additional input.
\end{remark}

\subsection{The algebraic exponential functor and the matching Betti fiber}

\begin{theorem}[Algebraic nonzero-scale realization]
\label{thm:algebraic-exponential}
For $\lambda\in k^\times$ and an ordinary representative
$A\in D^b(\MN(S\times\A^1))$, define
\begin{equation}\label{eq:algebraic-exponential-formula}
 \rho_{\lambda,k}(\mathsf Q_S A)
 =p_!\bigl(R_{\dR,S\times\A^1}(A)
             \otimes\mu^*\mathscr L_{\lambda,k}\bigr),
 \qquad \mathscr L_{\lambda,k}=\mathscr K_{\lambda,k}[-1].
\end{equation}
Here $p$ and $\mu$ are the two projections and
$\mathscr K_{\lambda,k}=(\Ocal_{\A^1_k},d-\lambda\,dt)$ is the
holonomic heart object. The formula is a well-defined algebraic functor
on the exponential derived quotient. It is tensor-compatible, commutes
with $f^*,f_*,f_!,f^!$, and has duality
\[
 \DD\rho_{\lambda,k}=\rho_{-\lambda,k}\DD.
\]
It is $t$-exact and faithful on the exponential heart. Its complexification
is Virk's realization of the Hodge realization, with its actual operation
maps. We henceforth denote this algebraic functor by $\rho_\lambda$.
\end{theorem}
\begin{proof}
All terms in \eqref{eq:algebraic-exponential-formula} are over $k$ by
\cref{thm:algebraic-interface}. The polynomial operator
$\partial_t-\lambda$ is bijective on $k[t]$: on a polynomial $v$ of
degree $m$ its inverse is
\[
 -\sum_{j=0}^{m}\lambda^{-j-1}\partial_t^jv.
\]
Thus the algebraic direct image of the exponential kernel to a point
vanishes; by duality the compactly supported direct image vanishes too.
Projection formula now shows that the displayed functor kills every
$p^*$-object. It therefore factors through the Verdier quotient, including
all its morphisms, rather than merely being independent of representatives
at the level of object classes.

The identities
\[
 \mathrm{sum}^*\mathscr L_{\lambda,k}
 \simeq\mathscr L_{\lambda,k}\boxtimes\mathscr L_{\lambda,k},
 \qquad i_0^*\mathscr L_{\lambda,k}=k
\]
are the addition and zero-section identities for the shifted exponential
kernel. Projection formula and Kunneth give tensor compatibility and the
unit, with their associativity constraints; see also Virk's
Propositions~6.4 and~6.8. Proper-support composition and base change first
give $f_!$ and $f^*$ compatibility. The natural forget-support map
$p_!\to p_*$ after the twist is an isomorphism on ordinary regular
input. Indeed, after $k\hookrightarrow\C$ it is exactly Virk's
forget-support isomorphism, proved in his Appendix~B. Algebraic base
extension is faithfully flat and commutes with the transfer complexes, so
it reflects this isomorphism. Duality changes the sign of the exponential
kernel, giving the displayed scale-reversing formula and the remaining
$f_*,f^!$ compatibilities. These are the same projection, support, and
adjunction maps as after complexification.

By \cref{thm:algebraic-interface}, the complexified ordinary input is
the underlying module of its Hodge realization. Thus the complexification
of \eqref{eq:algebraic-exponential-formula} is Virk's actual formula, not
an arbitrary isomorphic connection. Virk's Theorems~7.5--7.6 prove
$t$-exactness and heart faithfulness there. Faithful flatness reflects
cohomology vanishings over $k$, and the faithful Hodge quotient realization
of \cref{thm:quotient} reflects zero objects. Exactness then detects
images of morphisms and proves faithfulness of $\rho_{\lambda,k}$.
\end{proof}

\begin{proposition}[Comparison with the chosen rapid-decay fiber]
\label{prop:relative-Betti-interface}
Choose the direction used in \eqref{eq:betti-fiber} consistently with
$e^{-\lambda t}$, and let $s_0\in S(k)$ be a lisse point. The algebraic
fiber $\omega_{v}(N)=\rho_\lambda(N)_{s_0}$ and the chosen Betti fiber
have a natural tensor comparison
\[
 c_N:\omega_{\B,s_0}(N)\otimes_k\C
       \xrightarrow{\sim}\omega_v(N)\otimes_k\C.
\]
On a sufficiently small simply connected lisse analytic open $B$ about
$s_0$, these comparisons extend uniquely to a horizontal tensor
comparison with the analytified algebraic connection. On elementary
exponential data this is the usual rapid-decay integral comparison.
\end{proposition}
\begin{proof}
Normalized restriction $i_{s_0}^*[-d]$ commutes with the realization just
constructed. At a point its de Rham functor is the absolute exponential
de Rham functor: the ordinary part is $d_k$ by
\cref{thm:algebraic-interface}(iv), and the exponential part is its
twisted algebraic direct-image formula. The directional nearby-fiber
functor at infinity and the absolute de Rham--rapid-decay comparison
therefore give $c_N$, functorially in the absolute exponential object.
Equivalently, compute on a regular representative on the potential line:
the de Rham--rapid-decay theorem and the directional nearby-fiber
identification give the comparison of its two vector spaces. The maps
are natural in that representative and kill the constant subcategory, so
they descend to the quotient. This uses the period comparison of these
realizations, not an unproved equivalence of two entire absolute motivic
categories.
These are the absolute comparison inputs of
\cite{FresanJossenExp,Hien}; the directional convention and tensor fiber
are recorded in \cite[Definition~3.5 and Theorem~3.6]{Snodgrass}.
Cohomological variance is used on both sides; a homology pairing is
converted to this comparison by its duality, not by identifying a homology
space with itself as a cohomology space.

Parallel transport of a flat connection extends each $c_N$ uniquely over
$B$. For a morphism $N\to M$, the two resulting maps of connections are
horizontal and agree at $s_0$, hence agree on $B$. The same argument for
the tensor, symmetry, unit, and evaluation maps proves the tensor
coherences. It applies to all subquotients because the absolute comparisons
are already natural on the absolute exponential category and the
algebraic realization is exact. Thus we are not inferring naturality from
objectwise choices of a period matrix.

For elementary data, rapid-decay integrals are horizontal solutions of
the twisted Gauss--Manin connection and their values at $s_0$ are the
absolute comparison just used \cite{HienRoucairol,Hien}. Uniqueness of
horizontal continuation makes the two comparisons equal on $B$. In
particular the later identity $P=Yc$ uses this specific comparison, with
no algebraicity assertion for the entries of $c$.
\end{proof}

\subsection{Consequences of Virk's realization theory}\label{sec:Virk}

In this subsection $E(X)$ denotes the exponential Hodge derived quotient.
The following consequences also apply to our compatible realizations where
specified.

\begin{proposition}[Derived conservativity and reflection of the $t$-structure]
\label{prop:t-reflection}
Let $K\in E(X)$ and $\lambda\in\C^\times$.  Then
\[
  K\in E(X)^{\leq0}
  \Longleftrightarrow
  \real_\lambda(K)\in D_h^b(X)^{\leq0},
\]
and similarly for $\geq0$.  Thus $\real_\lambda$ is conservative on $E(X)$.
\end{proposition}

\begin{proof}
Virk proves $t$-exactness and faithfulness on the heart
\cite[Theorems~7.5--7.6]{Virk}.  Therefore
\[
  {}^pH^i\real_\lambda(K)
  \simeq \real_\lambda({}^pH^iK).
\]
If the left side vanishes, faithfulness on the heart gives ${}^pH^iK=0$.
Applying this degree by degree proves the assertions.
\end{proof}

\begin{proposition}[Exactness of the exponential Fourier transform]
\label{prop:FT-exact}
Let $V\to S$ be a vector bundle.  Virk's exponential Fourier transform
\[
  \mathsf{FT}_V:E(V)\longrightarrow E(V^\vee)
\]
is $t$-exact and induces an exact equivalence of exponential hearts.
\end{proposition}

\begin{proof}
Virk proves Fourier inversion and compatibility of $\mathsf{FT}_V$ with the
classical $D$-module Fourier transform under $\real_1$
\cite[Theorems~5.3 and 6.12]{Virk}.  With Virk's shifts, the classical Fourier
transform is $t$-exact.  Hence the realization of $\mathsf{FT}_V(K)$ lies in the
heart whenever $K$ does.  By \cref{prop:t-reflection},
$\mathsf{FT}_V(K)$ lies in the exponential heart.  Fourier inversion proves that
the induced exact functor on hearts is an equivalence.
\end{proof}

\section{Fixed parts and extension from dense opens}\label{sec:fixed}

\begin{definition}[Lisse and admissible categories]\label{def:lisse-objects}
An exponential heart object is $\lambda$-lisse when $\rho_\lambda$ is an
algebraic vector bundle with integrable connection. A $\lambda$-admissible
subcategory is a strictly full rigid tensor subcategory of this lisse heart,
with tensor product $\otimes_{\lis}$, closed under subquotients. Tannakian
arguments always take place in such a category.
\end{definition}

All tensor operations in this section are normalized as in
\eqref{eq:lisse-tensor}. Call $N\in\EM(S)$ lisse when $\rho_\lambda(N)$
is an algebraic vector bundle with integrable connection. Exactness,
faithfulness, and the usual closure properties of algebraic connections
make this a Serre subcategory. Work in its dualizable rigid envelope when
using Tannakian language.

\begin{lemma}[Lowest direct image and independent horizontal sections]\label{lem:lowest}\label{lem:horizontal-evaluation}\label{lem:lowest-direct-image}
For a connection $M$ on a smooth connected $d$-fold,
\[
 H^j(a_+M)=0\ (j<-d),\qquad
 H^{-d}(a_+M)=H^0_{\dR}(S,M)=\Gamma(S,M)^\nabla.
\]
Evaluation $\Ocal_S\otimes_k\Gamma(S,M)^\nabla\to M$ is injective and
its image is the maximal trivial algebraic subconnection.
\end{lemma}
\begin{proof}
Algebraic de Rham hypercohomology has no negative ordinary degree; the
perverse shift is $[d]$. Its lowest group is the kernel of the degree-zero
connection operator on global sections. This gives the displayed formula
also for a nonaffine base.

Horizontal sections independent over $k$ are independent over $K=k(S)$.
Indeed, in a shortest nontrivial rational relation normalize one coefficient
to one and differentiate. Minimality forces every remaining coefficient to
be a common differential constant, hence to lie in $k$. This contradicts
$k$-independence. Locally analytically, a horizontal section vanishing at
one point vanishes identically; equivalently a fundamental solution
matrix makes independent horizontal sections a constant full-rank matrix.
Evaluation is therefore a bundle injection. Every trivial subconnection
has a basis of global algebraic horizontal sections, proving maximality.
\end{proof}

\begin{theorem}[Algebraic exponential fixed part]\label{thm:fixed}\label{thm:fixed-part}\label{lem:constant-reflection-exp}
Let $N$ be lisse and set
\[
 C_N=\pH^{-d}(a_*N),\qquad
 N^{\fix}=\im\bigl(a^*C_N[d]\longrightarrow N\bigr).
\]
Then $\rho_\lambda(N^{\fix})$ is the maximal trivial algebraic
subconnection of $\rho_\lambda(N)$. An object has trivial connection
realization if and only if it is constant, namely of the form $a^*C[d]$.
The object $N^{\fix}$ is the maximal constant subobject of $N$.
\end{theorem}
\begin{proof}
Operation compatibility and \cref{lem:lowest} make the perverse cohomology
of $a_*N$ vanish below $-d$ after realization. Reflection gives that
vanishing in the motivic category. The lowest truncation map and adjunction
therefore define the displayed morphism. It realizes as horizontal
evaluation. Exact realization takes its image to the maximal trivial
subconnection.

If $Q$ realizes a trivial connection, its own evaluation map
$a^*C_Q[d]\to Q$ realizes an isomorphism, and hence is an isomorphism.
Conversely a constant object has constant connection realization. Apply
this to $N^{\fix}$. A morphism $a^*C[d]\to N$ corresponds by adjunction
to $C[d]\to a_*N$. The lowest-cohomology truncation and the $t$-structure
factor this map through $C_N[d]$. Thus every constant subobject is
contained in $N^{\fix}$.
\end{proof}

\begin{corollary}[Constants and their fiber functors]\label{cor:constants}\label{prop:constant-subquotients}
Constant lisse objects are closed under subquotients, finite direct sums,
normalized tensor products, and tensor duals. The functor $a^*[d]$ is
fully faithful on the absolute heart. On the constant subcategory, the
generic de Rham fiber is scalar extension from a $k$-valued absolute
fiber functor, and its actual comparison matrix is independent of $s$.
\end{corollary}
\begin{proof}
Subquotients of a trivial connection are trivial, so use
\cref{thm:fixed}. The other closure properties follow in the same way or
from normalized pullback. For full faithfulness, adjunction computes
$\Hom(a^*C[d],a^*D[d])$ as $\Hom(C,a_*a^*D)$. By the projection formula,
$a_*a^*D=D\otimes a_*\one_S$. Connectedness and the degree-zero direct
image give $H^0(a_*\one_S)=\one$ and no negative cohomology. Maps from
$C$ see just that degree-zero term, by truncation orthogonality. This gives
$\Hom(C,D)$. Pullback and comparison for the absolute object now give
the fiber-functor statement.
\end{proof}

\begin{remark}[Algebraic, not merely analytic, invariants]
On $\A^1_s$, $(\Ocal,d-ds)$ has the analytic horizontal section $e^s$
but no nonzero algebraic horizontal section: $p'=p$ has no nonzero
polynomial solution. The fixed-part theorem takes algebraic horizontals.
Finite Betti monodromy alone does not make an algebraic connection constant.
\end{remark}

Let $j:U\hookrightarrow S$ be a dense open immersion. Intermediate
extension in the exponential heart is the image of
$\pH^0j_!\to\pH^0j_*$; its formation commutes with exact realization.

\begin{lemma}[Lisse intermediate extension]\label{lem:middle}
A lisse exponential object $N$ is canonically $j_{!*}j^*N$. Restriction
between the lisse subcategories is fully faithful. If $Q_U\in\EM(U)$
realizes $L|_U$ for a connection $L$ lisse on $S$, then
$Q=j_{!*}Q_U$ is lisse and realizes $L$.
\end{lemma}
\begin{proof}
A lisse connection on $S$ has no nonzero holonomic subobject or quotient
supported in $S\setminus U$, and is the minimal extension of its
restriction. Exact realization reflects the absence of such boundary
objects. The natural adjunction morphisms therefore identify $N$ with
$j_{!*}j^*N$.

A morphism on $U$ induces a morphism of intermediate extensions. The
canonical identifications just proved extend it to $S$; a morphism with
zero restriction has boundary-supported image, hence is zero. This proves
full faithfulness. Finally
$\rho_\lambda(j_{!*}Q_U)=j_{!*}(L|_U)=L$. Reflection places $Q$ in the
lisse heart.
\end{proof}

\begin{proposition}[Extending invertible lifts]\label{prop:extend-line}
In the last assertion of \cref{lem:middle}, suppose $Q_U$ is invertible.
Then $Q$ is invertible on $S$.
\end{proposition}
\begin{proof}
Extend $Q_U^{-1}$ by intermediate extension to $Q'$. Its realization is
$L^{-1}$, so $Q'$ is lisse. The products $Q\otimes_{\lis}Q'$ and
$Q'\otimes_{\lis}Q$ are lisse and restrict to the unit on $U$. Applying
\cref{lem:middle} to these products and to the unit identifies both
products with $\one_{S,\lis}$. These isomorphisms extend the inverse
isomorphisms on $U$ and satisfy their coherence identities by faithful
restriction.
\end{proof}

\begin{remark}[What this does and does not say about opens]
Every generic differential subquotient of a fixed lisse connection has a
unique lisse model on $S$: take the saturated differential subobject in
the holonomic category, then its quotient. Coherent modules with integrable
connection on a smooth characteristic-zero variety are locally free, so
no interior singularity is introduced. Morphisms extend by the same
minimal-extension property. The preceding proposition allows an
individually constructed motivic rank-one lift to be returned to that
fixed base. It does not assert that the intersection of infinitely many
dense opens is open, or that finite tensor generation means finitely many
tensor constructions. The corresponding lisse-extension and full-faithfulness
arguments apply to finite diagrams in the generic motivic category.
\end{remark}

\section{Fourier fibers and ordinary geometric constituents}\label{sec:fourier}\label{sec:rank-one}

For this section ordinary geometric input means a realization of an
ordinary Nori object, before exponentiation. We will verify the
smooth-projective realization of its relevant simple local-system
constituents in \cref{lem:projective-constituents,thm:nearby-geometric}.
The comparison of the broader Nori and Ayoub geometric-origin categories
in \cite[Corollary~5.15 and Proposition~5.17]{JacobsenComparison} is
background, not an input to that verification. No irregular
Riemann--Hilbert correspondence is being used to algebraize a connection.

\begin{externalinput}[The Fourier comparison used here]\label{input:fourier}
For regular geometric input on $S\times\A^1_t$, use the normalized
partial Fourier--Laplace transform. The algebraic argument in
\cref{lem:graphs} gives a connection on $S\times\Gm$ after shrinking $S$.
For a pure polarizable minimal extension $\mathcal T$ on
$S\times\mathbb P^1_t$, Sabbah's Proposition~5.8, Corollary~5.20, and
sequences (5.21)--(5.22) compare the Fourier cycles at zero with ordinary
cycles at $t=\infty$ \cite{SabbahMonodromy}. Mixed input is reduced using
its strict weight filtration and exact transform/cycle functors.
\end{externalinput}

\begin{lemma}[Finite graph reduction and nonzero-scale lissity]\label{lem:graphs}\label{lem:nonzero-lisse}\label{lem:finite-graph}
For regular geometric perverse input $K_*$ on $S\times\A^1_t$, after
shrinking $S$ there is a finite etale cover on which all dominating
singular multisections split into pairwise disjoint graphs $t=u_i(s)$.
The localized partial transform is a connection on $S\times\Gm$.
\end{lemma}
\begin{proof}
Take a finite Whitney stratification adapted to the regular input. Delete
the closures of the images of strata that do not dominate $S$. Each
remaining proper stratum has dimension $d$: it dominates a $d$-dimensional
base and lies properly in a $(d+1)$-fold. Its closure is generically finite
over $S$. After taking the closures in $S\times\mathbb P^1$ and shrinking,
these multisections miss infinity and are finite etale. A common finite
Galois refinement splits them into pairwise disjoint sections. We use $S$
for this cover until the final descent. For the characteristic-variety
argument extend scalars to $\C$ and suppress that extension in the
notation; this is the field of the cited statements in \cite{HTT}.
All input modules and the partial Fourier transform were already defined
over $k$. For the resulting regular holonomic module $M$, the
characteristic variety at finite $t$ is contained in the zero section
and the conormals
\[
 T^*_{\Gamma_i}(S\times\A^1_t)
   =\{a(dt-du_i):a\in\A^1\},\qquad \Gamma_i=\{t=u_i(s)\}.
\]
Since each $u_i$ is regular, its graph is closed in $S\times\mathbb P^1$
and disjoint from $D_\infty=S\times\{\infty\}$. Thus the meromorphic
extension $\overline M=j_+M$, where
$j:S\times\A^1\hookrightarrow S\times\mathbb P^1$, is a meromorphic
connection near $D_\infty$. It is regular there: algebraic regular
holonomicity is preserved by this open direct image
\cite[Theorem~6.1.5(ii)]{HTT}. Regularity at infinity is therefore a
consequence of the input, not an additional hypothesis.

Set $Y=S\times\Gm$, with scale coordinate $\lambda$, and
$Z=Y\times\mathbb P^1_t$, with proper
projection $q:Z\to Y$. Pull back $\overline M$ as a differential module
and twist by the Fourier kernel with connection $d-d(\lambda t)$.
Denote the resulting meromorphic module by $\Ncal$. Its direct image
$q_+\Ncal$ computes the localized normalized partial transform. At finite
$t$, twisting by a nonsingular connection leaves the characteristic
variety unchanged, so its nonzero covectors are among $a(dt-du_i)$,
with no $d\lambda$-component. None annihilates the $t$-fiber direction.

Near infinity put $x=t^{-1}$. The logarithmic characterization of
regular connections \cite[Theorem~5.3.7]{HTT} supplies coherent
logarithmically stable submodules containing any chosen finite set of
local meromorphic generators. Taking their finite sum gives a coherent
lattice $L$ with $L[x^{-1}]=\overline M$, stable under
$x\partial_x$ and the parameter derivations $\partial_{s_j}$.
Pull $L$ back independently of $\lambda$. For the formal kernel generator
$e$ the sign convention above gives
\[
 \partial_\lambda e=-x^{-1}e,\qquad
 \partial_x e=\lambda x^{-2}e.
\]
For local generators $m_a$ of $L$ one has
\[
 \partial_\lambda^n(m_ae)=(-1)^n x^{-n}m_ae.
\]
Consequently $Le$ generates $\Ncal$ as a $\Dcal_Z$-module. The filtration
$F_p\Ncal=\Dcal_{Z,\le p}(Le)$ for $p\ge0$, and $F_p\Ncal=0$ for $p<0$,
is therefore exhaustive and good. The operators
\[
 x\partial_\lambda,\qquad
 x\partial_x+\lambda\partial_\lambda,\qquad
 \partial_{s_j}
\]
preserve $Le$. They preserve every $F_p\Ncal$: if $P$ is one of these
operators and $Q$ has order at most $p$, then
$P(Qv)=Q(Pv)+[P,Q]v$, with $[P,Q]$ of order at most $p$.
Their degree-one symbols thus annihilate $\gr_F\Ncal$, and near infinity
\begin{equation}\label{eq:fourier-infinity-characteristic}
 \operatorname{Char}(\Ncal)\subseteq
 \{x\xi_\lambda=0,\quad x\xi_x+\lambda\xi_\lambda=0,\quad
                         \xi_{s_j}=0\text{ for all }j\}.
\end{equation}
For $x\ne0$ this is the zero section. For $x=0$, invertibility of
$\lambda$ forces $\xi_\lambda=0$, leaving only the conormal to infinity.
No nonzero covector in this conormal annihilates the $t$-fiber direction.

Proper-image coherence is \cite[Theorem~2.5.1]{HTT}; the
characteristic-variety estimate is specifically Remark~2.5.2 there.
That estimate places the characteristic variety of every cohomology
module of $q_+\Ncal$ in the zero section.
Such a coherent differential module is an $\Ocal_Y$-coherent, hence
locally free, integrable connection \cite[Proposition~2.2.5]{HTT}.
Concentration in degree zero is a separate fact: the normalized partial
Fourier transform is locally induced by the relative Weyl-algebra
Fourier isomorphism and is exact; localization is exact as well.
This proves lissity after extension to $\C$. Algebraic base extension
commutes with the transfer complexes computing the transform. Faithful
flatness reflects vanishing of unwanted cohomology and descends
$\Ocal$-coherence and local freeness of the resulting connection.
Thus lissity holds over $k$ and then descends along the finite etale
cover. No logarithmic lattice over $k$ was inferred solely from the
complex-field textbook theorem.

For comparison, the corresponding analytic result is
\cite[Theorem~1.11(2) and Corollary~1.12]{DouaiSabbah}.
Its noncharacteristic condition follows from the displayed graph
conormals: a covector pulled back from $S$ has zero $dt$-component,
so it intersects them only in zero. This reference is not needed for
the algebraic characteristic-variety argument above.
\end{proof}

\begin{lemma}[Fixed fiber and topological nearby local system]
\label{lem:fiber-nearby}\label{prop:fiber-nearby}
After the shrinking of \cref{lem:graphs}, a fixed nonzero Fourier fiber
and the \emph{topological} nearby-cycle local system at $\lambda=0$
have isomorphic underlying local systems on $S$, after forgetting the
commuting nearby monodromy.
\end{lemma}
\begin{proof}
First identify the algebraic fixed fiber. Write $\Fcal_*$ for the
localized transform, and let
$i_{\lambda_0}:S\hookrightarrow S\times\Gm$ be the slice at
$\lambda_0\in k^\times$. For $K_*=R_{\dR}(A)$ the identification is
\begin{equation}\label{eq:fourier-fixed-fiber}
 i_{\lambda_0}^{*,\mathrm{norm}}\Fcal_*
       \simeq \rho_{\lambda_0}(\mathsf Q_S A)|_S.
\end{equation}
Here normalized restriction means $i_{\lambda_0}^*[-1]$ in the
perverse six-operation convention, or ordinary restriction of the
underlying connection. Indeed, the characteristic bounds in
\cref{lem:graphs} have no $d\lambda$-component, so the slice is
noncharacteristic both before and after direct image. Apply differential-module
base change and noncharacteristic restriction
\cite[Theorems~1.7.3 and~2.4.6]{HTT}, then the forget-supports comparison
in \cref{thm:algebraic-exponential}. The restricted kernel is
$\mathscr K_{\lambda_0}$; the normalization gives
$\mathscr L_{\lambda_0}=\mathscr K_{\lambda_0}[-1]$, exactly as in
\eqref{eq:algebraic-exponential-formula}.

The local system on $S^{\mathrm{an}}\times\C^\times$ is a representation
of $\pi_1(S)\times\mathbb Z$. Restriction to a fiber forgets the second
operator. Topological nearby cycles have the same representation of
$\pi_1(S)$ and retain the second operator as nearby monodromy. Choose
a path from the fixed scale to a punctured neighborhood of zero. Changing
its winding changes the isomorphism by a power of the commuting operator,
not the underlying isomorphism class or its constituents.
\end{proof}

\begin{proposition}[The regular-specialization bridge]
\label{prop:regular-cycle-bridge}
For the partial Fourier transform of the regular geometric input used in
\cref{input:fourier}, moderate algebraic nearby cycles at $\lambda=0$
realize the topological nearby cycles in \cref{lem:fiber-nearby}.
Consequently those moderate cycles and a fixed nonzero Fourier fiber have
the same underlying $S$-local-system constituents after forgetting the
nearby-monodromy operator. This assertion uses regular specialization
along $\lambda=0$, not just lissity on $S\times\Gm$.
\end{proposition}
\begin{proof}
Work with the pushed-forward partial transform $\Fcal$ on
$S\times\A^1_\lambda$, before localizing in $\lambda$. Its analytification
is regular at every finite Fourier scale by
\cite[Theorem~1.11(1)]{DouaiSabbah}. The hypotheses apply locally on
$S^{\mathrm{an}}$: on a sufficiently small relatively compact
neighborhood the finitely many $u_i$ are bounded, so one disc contains
all the singular graphs. The regular meromorphic extension at $t=\infty$
was established in \cref{lem:graphs}. No global boundedness of the graphs
or purity of the input is required.

By \cref{lem:graphs}, $\Fcal|_{\lambda\ne0}$ is a connection. Thus
$\Fcal(*\{\lambda=0\})^{\mathrm{an}}$ is a regular-singular meromorphic
connection along the smooth divisor $\lambda=0$. The classical
logarithmic comparison now applies; see
\cite[II, Proposition~5.4, Remark~5.5(ii), and \S6]{DeligneRegular}.
In a local logarithmic model $d+B\,d\lambda/\lambda$, the residue
summands, with exponents taken modulo $\mathbb Z$, compute the moderate
nearby cycles, while $\exp(-2\pi iB)$ is the nearby monodromy of the
horizontal local system. Integrability makes this identification
compatible with the $S$-connection. The local comparisons are natural
and glue, with the perverse shift $[-1]$ on topological nearby cycles.
Localization at $\lambda=0$ changes neither nearby-cycle object.
This proves the comparison directly on the transform, for mixed as well
as pure regular input. Apply \cref{lem:fiber-nearby} for the constituent
assertion.

For the comparison with ordinary cycles at infinity used below, retain
Sabbah's kernel notation
$\mathcal F\mathcal T=p^+\mathcal T[*\infty]\otimes e^{-t\lambda/z}$.
Its regular specializability at finite $\lambda$ is
\cite[Proposition~4.1(ii)]{SabbahMonodromy}; Proposition~4.1(i) concerns
the different, possibly irregular, $t'=0$ direction. The projective
cycle comparisons remain those of Proposition~5.8 and Corollary~5.20.
The bridge just proved does not require a de Rham comparison for an
arbitrary irregular module before projective direct image.
\end{proof}

\begin{remark}[The lissity-only assertion would be false]
The connection $\Ecal^{1/\lambda}$ on a punctured disc has a trivial
rank-one analytic horizontal local system, but its formal type is purely
irregular at zero and its moderate nearby cycles vanish. Its topological
nearby local system has rank one. It is therefore essential to insert
\cref{prop:regular-cycle-bridge} before using the topological product
argument in the algebraic-cycle proof. This example does not satisfy the
regular-singular conclusion for the intended Fourier transform.
\end{remark}

\begin{proposition}[Unipotent comparison through two triangles]\label{prop:two-triangles}
Let $t'=t^{-1}$ and let $q:S\times\mathbb P^1_t\to S$ denote the
proper projection after taking cycles in the Fourier coordinate. Set
\[
 V=\psi_{\lambda,-1}(\mathcal F\mathcal T),\qquad W=\ker N_\lambda.
\]
Every simple constituent of every perverse cohomology of $q_+V$ occurs
among the perverse-cohomology constituents of the proper direct images of
\begin{equation}\label{eq:unipotent-geometric-sources}
 i_{\infty,+}\ker N_{t'},\qquad
 \mathcal T,\qquad
 i_{\infty,+}\psi_{t',-1}\mathcal T.
\end{equation}
All cycles here are perverse-normalized.
\end{proposition}
\begin{proof}
Before $q_+$, Sabbah's (5.22) and the first sequence of (5.21) give
\begin{align}
0&\longrightarrow i_{\infty,+}\ker N_{t'}
 \longrightarrow W\longrightarrow\mathcal T\longrightarrow0,
 \label{eq:upstream-one}\\
0&\longrightarrow W\longrightarrow V
 \longrightarrow i_{\infty,+}\psi_{t',-1}\mathcal T\longrightarrow0.
 \label{eq:upstream-two}
\end{align}\label{eq:sabbah-comparison}
Those sequences are stated before the subsequent dimension-one
specialization in Sabbah's argument. Apply derived proper direct image to
obtain two distinguished triangles. For any triangle $A\to B\to C\to$,
the segment
$\pH^jA\to\pH^jB\to\pH^jC$ gives a short exact sequence whose middle
object is $\pH^jB$, whose subobject is a quotient of $\pH^jA$, and whose
quotient is a subobject of $\pH^jC$. Apply this observation
first to \eqref{eq:upstream-one}, then to \eqref{eq:upstream-two}, for
each $j$. Finite length gives exactly the asserted constituent containment.
No exactness of $q_+$ on the heart, and no interchange of a constituent
filtration with a derived functor, is asserted.
\end{proof}

\begin{lemma}[Generic smooth-projective realization of constituents]
\label{lem:projective-constituents}
Let $S/k$ be smooth, connected, and quasi-projective, and let
$K\in D^b(\MN_{\Q}(S))$. Write $B(K)$ for its complex Betti
realization. On a dense open $U\subset S$, the cohomology sheaves of
$B(K)|_U$ are local systems, and every simple constituent is a direct
summand of $R^i\pi_*\C$ for some smooth projective morphism
$\pi:Y\to U$. The family and degree may depend on the constituent.
A finite collection of $K$ has a common such open. The assertion also
holds after finite coefficient extension and passage to idempotent
summands.
\end{lemma}
\begin{proof}
Tubach's compact generators for $\mathsf{DN}(S)$ are
$f_\sharp\Q_Y(n)$, with $f:Y\to S$ smooth and $n\in\mathbb Z$
\cite[Corollary~4.19]{Tubach}. A compact object therefore belongs to a
finite thick construction from finitely many such generators. Smooth
purity identifies their Betti realizations, up to shifts and constant
Tate twists, with $Rf_!\C_Y$. This uses the established ordinary Betti
realization, independently of the algebraic realization construction in
\cref{thm:algebraic-interface}.

A finite affine cover and the localization triangles reduce to
quasi-projective $Y$. Take a projective compactification over $S$, then
resolve it and principalize the boundary without changing $Y$
\cite[Theorems~35--36]{KollarResolution}. We obtain
$Y\subset\overline Y$, with $\overline Y$ smooth,
$\overline f:\overline Y\to S$ projective, and
$D=\overline Y\setminus Y$ a simple-normal-crossings divisor. The
localization triangle is
\[
 Rf_!\C_Y\longrightarrow R\overline f_*\C_{\overline Y}
 \longrightarrow R(\overline f|_D)_*\C_D\longrightarrow.
\]
The finite alternating resolution of $\C_D$ by the constant sheaves on
the closed intersections $D_I$ expresses the last term through smooth
varieties projective over $S$. Thus $B(K)$ belongs to the thick
subcategory generated by a finite list $Rp_{a,*}\C_{Z_a}$, where
$Z_a$ is smooth and $p_a:Z_a\to S$ is projective. The maps $p_a$ need
not yet be smooth; it is the closed intersections, not the open boundary
strata, that supply these projective maps.

Remove the images of nondominating components and, for the remaining
maps, the images of their nonsmooth loci. Properness and characteristic-zero
generic smoothness give a common dense open $U$ over which all $p_a$
are smooth projective. Their cohomology sheaves $R^i(p_a|_U)_*\C$ are
semisimple local systems
\cite[Proposition~4.2.5 and Theorem~4.2.6]{DeligneHodgeII}.
Let $\Sigma$ be their finite set of simple constituents. Local systems
whose composition factors belong to $\Sigma$ form a Serre subcategory.
Complexes with cohomology in that subcategory form a thick subcategory:
the long exact cohomology sequence of a triangle uses only subquotients
and extensions, and retracts preserve the same property. It follows that
all simple constituents of $B(K)|_U$ belong to $\Sigma$. Semisimplicity
of the displayed smooth-projective systems makes each such constituent
an actual direct summand of one of them.

Tate twists do not change the underlying complex local systems. For a
finite coefficient field, forget its action, apply the rational argument,
and take the complex summand for the specified embedding. Idempotent
completion introduces no new simple constituents. Apply the construction
to a finite list at once to obtain the common-open assertion. No splitting
of an arbitrary mixed local system, and no motivic lift of an arbitrary
complex projector, is asserted.
\end{proof}

\begin{lemma}[Torsion of smooth-projective rank-one constituents]
\label{lem:projective-rank-one}
A rank-one complex local system which, on a dense open of a smooth
connected variety, is a constituent of $R^i\pi_*\C$ for a smooth
projective $\pi$ has finite monodromy.
\end{lemma}
\begin{proof}
Semisimplicity makes it a direct summand on that open. Deligne's
determinant theorem for sub-local systems of algebraic variations gives
finite tensor order
\cite[Corollary~4.2.8(iii)(b)]{DeligneHodgeII}; equivalently, apply
Lam--Litt's published Lemma~3.5, whose statement allows a smooth variety
of any dimension \cite{LamLitt}. Its geometric-origin hypothesis is now
satisfied by an actual smooth projective family. The integral structure
needed for torsion comes from $R^i\pi_*\mathbb Z$ modulo torsion, not
merely from a rational structure on a geometric-origin category. A
complex rank-one summand need not itself have a rank-one integral lattice.
Finally, inclusion of a dense open in a smooth connected variety induces
a surjection on fundamental groups, so finiteness holds on the original
lisse base as well.
\end{proof}

\begin{theorem}[Nearby-cycle geometricity]\label{thm:nearby-geometric}
Every simple lisse constituent of the moderate nearby-cycle object at
$\lambda=0$ of a partial Fourier transform of regular geometric input is,
on a suitable common dense open, a direct summand of $R^i\pi_*\C$ for
a smooth projective family $\pi$. In particular it is of ordinary
geometric origin in the smooth-proper sense.
\end{theorem}
\begin{proof}
We identify ordinary Nori objects containing the Betti constituents
needed in the Fourier comparison. For a rational ordinary Nori
representative $M$ on $S\times\A^1$, take its weight pieces
$M_w=\gr^W_wM$ in the Nori category. Existence and strictness of this
filtration are \cite[Corollary~6.16 and Proposition~6.17]{IvorraMorel}.
The established exact Nori-to-Hodge realization preserves weights
\cite[Theorem~0.1]{Tubach}. Put
$\overline M_w=j_{!*}M_w$, with
$j:S\times\A^1\hookrightarrow S\times\mathbb P^1$.
Intermediate extension is an ordinary Nori operation and preserves
purity \cite[\S6.7, Proposition~6.20]{IvorraMorel}.
Its pure Hodge realization decomposes into polarizable minimal-extension
pieces $\mathcal T$ by strict support
\cite[\S1.2 and Theorem~1.3]{SaitoGuide}. Their underlying Betti objects
are direct summands of $B(\overline M_w)$. We need only these summands
of the realized object; we do not lift arbitrary complex projectors to
motives.

Let $q:S\times\mathbb P^1\to S$. For each such $\mathcal T$,
additivity of derived direct image and of perverse cohomology gives
\[
 \pH^a Rq_*B(\mathcal T)
 \quad\text{as a direct summand of}\quad
 B\bigl(\pH^a q_*\overline M_w\bigr).
\]
Here $B(\mathcal T)$ denotes its complex Betti perverse sheaf. The
object on the right is the realization of an ordinary Nori object on
$S$. No exactness of $q_*$ on the perverse heart is used.

For ordinary cycles at infinity use the chart $x=t^{-1}$. The
perverse-normalized unipotent nearby-cycle functor is defined on
ordinary Nori motives and is compatible with Betti realization
\cite[Corollary~3.14 and \S3.5]{IvorraMorel}. It therefore sends the
containing Nori objects to ordinary Nori objects on $S$ containing the
required unipotent Betti summands. The other eigenvalues cause no change
of category: geometric quasi-unipotence makes each monodromy eigenvalue
$\zeta$ a root of unity; see
\cite[(1.1.5) and (2.1.6)--(2.1.7)]{SaitoGuide}.
On the punctured $x$-chart tensor with the Kummer local system of
monodromy $\zeta^{-1}$ and take unipotent cycles. This extracts the
$\zeta$-part. The Kummer system is an Artin summand of a finite etale
pushforward after a finite cyclotomic coefficient extension, so these
are again ordinary Nori operations. The eigenvalue here is the Betti
monodromy eigenvalue; Sabbah's index $-1$ denotes its unipotent part.
Every constituent of $\ker N_{t'}$ is already a constituent of the
unipotent nearby-cycle object. Since $q\circ i_\infty=\id_S$, its
infinity-supported direct-image term requires no passage of an
arbitrary subobject through a nonexact direct-image functor.

Now use \cref{prop:regular-cycle-bridge}. For pure input the
non-unipotent Fourier comparison uses precisely the ordinary cycles
just considered; the unipotent comparison uses the three sources in
\cref{prop:two-triangles}. Their simple lisse constituents thus occur
in the Betti realizations of finitely many ordinary Nori objects on
$S$. For mixed input, exactness of normalized Fourier transformation
and nearby cycles, together with the strict finite weight filtration,
reduces constituent containment to these pure pieces. Finite coefficient
extensions are handled by the rational containing objects and their
character summands, as in \cref{lem:projective-constituents}.

All weights, relevant perverse degrees, and eigenvalues form finite
lists. Apply \cref{lem:projective-constituents} to their containing
Nori objects and shrink once. If the graph-splitting cover of
\cref{lem:graphs} has been retained, the same conclusion holds downstairs:
finite etale direct image is exact on local systems and is an ordinary
Nori operation, while the unit and trace composite on a local system
is multiplication by the degree. Thus its constituents downstairs
occur in the direct images of the containing objects, to which
\cref{lem:projective-constituents} applies on $S$. This proves the
stated smooth-projective realization, not just closure in a broadly
defined geometric-origin category.
\end{proof}

\begin{corollary}[Finite Betti monodromy of rank-one factors]\label{thm:finite-betti}\label{cor:rankone-finite}
A rank-one differential subquotient, defined over $k$, of a fixed nonzero
Fourier fiber of regular geometric input has finite Betti monodromy on a
suitable dense smooth open.
\end{corollary}
\begin{proof}
By \cref{lem:fiber-nearby,prop:regular-cycle-bridge,thm:nearby-geometric},
each rank-one Betti constituent of the fixed fiber is, on a common dense
open, a direct summand of the cohomology of a smooth projective family.
The local system of a rank-one differential subquotient is such a
constituent because horizontal realization is exact on connections.
Apply \cref{lem:projective-rank-one}. This proves finite Betti monodromy,
not regular singularity or finite tensor order of the original algebraic
connection; the latter distinctions remain essential in
\cref{thm:arithmetic-kernel}.
\end{proof}

\begin{remark}[The two-graph family]\label{rem:two-graph}
Over the base $s\ne0$, for the family $y^2=t(t-s)$, the local system extends at $t=\infty$, so
${}^p\!\psi_{t',-1}\Tcal$ has rank one, $N_{t'}=0$, and trivial
$s$-monodromy.  In ordinary topological degrees the cohomology in degrees $0$ and $2$
vanishes because there are no invariant or coinvariant vectors. Since the
local monodromies at $0,s$ are nontrivial, the middle-extension and
punctured-curve Euler characteristics agree, and
$\chi(\mathbb P^1\setminus\{0,s\},\mathcal L)=0$; hence
$q_+\Tcal=0$.  Sabbah's upstream exact sequence gives
$\dim\ker N_\lambda=1$, whereas the unipotent nearby-cycle object has rank
two.  Thus $N_\lambda$ has a single Jordan block and the two rank-one
Jordan--H\"older constituents are trivial, as in the confluent system
$M(1/2,1,\lambda s)$.
\end{remark}

\section{The arithmetic kernel and rank-one lifts}\label{sec:arithmetic}

\begin{proposition}[Picard $1$-motive convention]
\label{prop:picard-convention}
Let $U$ be smooth and let $\overline U$ be a smooth proper compactification
with normal-crossings boundary $D$.  With the covariance conventions used in
this paper,
\begin{equation}\label{eq:pic-plus}
  T_H\!\left(\operatorname{Pic}^{+}(U)\right)
  \simeq H^1(U,\mathbb Z(1)),
  \qquad
  \operatorname{Pic}^{+}(U)
  =\left[\operatorname{Div}^{0}_{D}(\overline U)
     \longrightarrow\operatorname{Pic}^{0}(\overline U)\right].
\end{equation}
A morphism $\Q(0)\to\operatorname{Pic}^{+}(U)_{\Q}$ is represented by a
rational boundary divisor in the kernel of the map to
$\operatorname{Pic}^{0}(\overline U)\otimes\Q$.  After multiplication by an
integer making the divisor principal, say $\operatorname{div}(u)$, its de Rham
realization is the logarithmic class $[d\log u]$.
\end{proposition}

\begin{proof}
This is the cohomological Picard $1$-motive and its Hodge and de Rham
realizations as constructed by Barbieri--Viale and Srinivas; see
\cite[Sections~2--4]{BarbieriVialeSrinivas} and
\cite[Section~10]{DeligneHodgeIII}.
\end{proof}

\begin{externalinput}[Degree-one arithmetic realization]\label{input:one-motives}
Use the cohomological Picard $1$-motive
\[
 \operatorname{Pic}^{+}(U)=
 [\operatorname{Div}^{0}_{D}(\overline U)\to
   \operatorname{Pic}^{0}(\overline U)]
\]
for a smooth compactification with normal-crossings boundary. Its realization
is $H^1(U)(1)$. A rational boundary divisor giving a morphism from the
weight-zero lattice object realizes, when made principal, as its logarithmic
de Rham class \cite{BarbieriVialeSrinivas}.
The de Rham--Betti realization of $1$-motives over $\overline\Q$ is fully
faithful with image closed under subquotients
\cite[Theorem~9.14]{HuberWustholz}. The comparison with degree-one Nori
motives is \cite{AyoubBarbieriViale}.
\end{externalinput}

\begin{theorem}[Arithmetic exponential kernel]\label{thm:kernel}\label{thm:arithmetic-kernel}
Let $U/k$ be smooth and connected and $L$ a rank-one algebraic integrable
connection over $k$ with finite Betti monodromy. On a dense affine open
$U^\circ$ there are $f\in\Ocal(U^\circ)$ and a finite-order algebraic
rank-one connection $A$ such that
\[
 L|_{U^\circ}\simeq\Ecal^f\otimes A.
\]
\end{theorem}
\begin{proof}
The finite Betti character defines a finite etale cover and its character
idempotent over $k$; algebraically closed extension does not change finite
etale covers in characteristic zero, including for nonproper varieties
\cite[Remark~3.3(c)]{MilneEtale}. Let $A_0$ be its finite Artin
connection and replace $L$ by $L_0=L\otimes A_0^{-1}$. On a dense affine
open trivialize its underlying line bundle and write $\nabla=d+\omega$.
Integrability gives $d\omega=0$, and trivial monodromy gives
\[
 \int_\gamma\omega\in2\pi i\mathbb Z
 \quad(\gamma\in H_1(U^{\mathrm{an}},\mathbb Z)).
\]
Define the integral Betti class $\eta$ by division of these periods by
$2\pi i$. Comparison sends $[\omega]$ to $2\pi i\eta$. If $\eta=0$,
comparison implies $[\omega]=0$, and affine algebraic de Rham theory
supplies $F\in\Ocal(U)$ with $\omega=dF$. Then $L_0=\Ecal^{-F}$.

Otherwise the \emph{specified} pair $([\omega],\eta)$ gives the morphism
\begin{equation}\label{eq:tate-line}
 \Q(-1)\longrightarrow H^1_{\dRB}(U),
\end{equation}
with our convention that this Tate period is $2\pi i$. Twisting gives
\begin{equation}\label{eq:tate-twist}
 \Q(0)\longrightarrow H^1_{\dRB}(U)(1).
\end{equation} By \cref{input:one-motives}, it lifts to
the specified morphism $\Q(0)\to\operatorname{Pic}^{+}(U)_\Q$.
This is a rational boundary divisor $\Delta$ whose Picard class is zero
in $\operatorname{Pic}^0(\overline U)\otimes\Q$.

Choose $N>0$ clearing its denominators and killing its torsion Picard class.
Then $N\Delta=\operatorname{div}(u)$ for a function with no zeros or
poles on $U$, so $u\in\Ocal(U)^\times$. Compatibility with the specified
morphism gives
\[
 N[\omega]=[d\log u]\quad\hbox{in }H^1_{\dR}(U/k).
\]
Since $U$ is affine, closed one-forms modulo exact global forms compute
this cohomology. Thus $N\omega-d\log u=dF$ for some regular $F$, and
\[
 L_0\simeq\Ecal^{-F/N}\otimes
 (\Ocal_U,d+N^{-1}d\log u).
\]
The $N$th power of the second factor has horizontal algebraic generator
$u^{-1}$ and is trivial. Tensor back by $A_0$. This proves the result
without a relative functional-period theorem.
\end{proof}

\begin{proposition}[Realizing the algebraic factors]\label{prop:realize-line}
At scale $\lambda\in k^\times$, $\Ecal^f\otimes A$ in
\cref{thm:kernel} has an invertible exponential motivic lift on $U^\circ$.
If the connection extends lisse to a given smooth base, so does an
invertible lift.
\end{proposition}
\begin{proof}
Use the graph potential $f/\lambda$ in \cref{lem:graph}. Its inverse
is the graph with the negative potential. A finite-order connection is a
rank-one summand of a finite etale pushforward; over $k$ its character
idempotent defines a rank-one Artin motive. Insert it on the zero graph
and take its normalized tensor product with the exponential graph object.
Both factors are invertible and realize the desired factors. The extension
assertion is \cref{prop:extend-line}.
\end{proof}

Let $\eta=\Spec k(S)$ be the generic point.  We write
\[
  \EMN(\eta):=\varinjlim_{U\subset S}\EMN(U),
\]
where objects and morphisms are identified after restriction to a smaller
nonempty smooth open.  Restriction is exact and compatible with the normalized tensor product, so every
finite diagram in this filtered $2$-colimit has a common model and the generic
realization is an exact faithful tensor functor to algebraic differential
modules over $k(S)$.

Let $\Tcal_{\mathrm{KZ}}(\eta)$ denote the filtered union of all finitely
generated rigid Tannakian subcategories of $\EMN(\eta)$ generated by
dualizable restrictions of elementary relative Kontsevich--Zagier exponential
data.

Let $\Dcal$ denote the differential tensor category generated by the realizations.

\begin{definition}[Rank-one saturation]\label{def:RS}
The pair $(\Tcal,\rho_\lambda)$ is rank-one saturated if for every invertible
$L\in\Dcal$ there is an invertible object $\mathcal L$ in the ambient
relative exponential Nori category such that
\[
  \rho_\lambda(\mathcal L)\simeq L.
\]
\end{definition}

\begin{theorem}[Rank-one saturation on a fixed lisse model]\label{thm:saturation}
Let $\Tcal$ be a finitely generated rigid subquotient-closed lisse
subcategory of the generic exponential Nori envelope, modeled on $S$.
Suppose its objects have regular geometric pre-Fourier representatives,
as supplied by the exponential quotient and the ordinary geometric
coefficient system. Let $\Dcal$ be the differential tensor category
generated over $K$ by their realizations and differential subquotients.
Every invertible object of $\Dcal$ has an ambient invertible exponential
motivic lift. The lift can be modeled on $S$ whenever the differential
object is modeled lisse there.
\end{theorem}
\begin{proof}
An invertible object $L\in\Dcal$ is a differential subquotient of a
finite tensor construction in realized generators. Choose its motivic
counterpart $B$ and a common open model. The quotient description is
essentially surjective on the heart, so choose an ordinary geometric
representative $K_B$ for $B$. At nonzero scale the representative realizes
as its partial Fourier fiber. Ordinary tensor constructions, convolution,
and the six operations stay within regular geometric input before
exponentiation; no claim of regularity of the exponential output is made.

Apply \cref{thm:finite-betti} to $L$ after shrinking. It has finite
Betti monodromy there. It is algebraic over $k$, so \cref{thm:kernel}
applies. \Cref{prop:realize-line} gives the ambient invertible lift on a
dense affine open, and \cref{prop:extend-line} returns it to $S$ if needed.
This is an object-by-object argument on one fixed lisse model, not an
intersection of infinitely many opens. Rank-one objects with transcendental
connection coefficients are not fed into the arithmetic theorem; extension
of differential constants is handled later in \cref{sec:pv-base-change}.
\end{proof}

\begin{theorem}[Generic rank-one saturation]\label{thm:global-RS}
For every $\lambda\in k^\times$, every finitely generated rigid Tannakian
subcategory of $\Tcal_{\mathrm{KZ}}(\eta)$ is rank-one saturated.
\end{theorem}
\begin{proof}
Every object of the exponential heart has an ordinary perverse-Nori
representative. Its Hodge realization is regular geometric input, and
convolution and the ordinary geometric operations retain that property
before the Fourier realization. A finite collection has a common smooth
open model. Apply \cref{thm:saturation} to a tensor construction containing
the given rank-one differential subquotient. The extension statement in
\cref{prop:extend-line} returns the lift to any fixed lisse model when
needed. No infinite intersection of separately chosen opens is taken.
\end{proof}

\subsection{An optional split criterion}

\begin{definition}[Split Fourier-geometric criterion]\label{def:split-FG}
Let $\Tcal$ be lisse at a scale $\lambda\in k^\times$ and let $\Dcal$
be its differential tensor category. For each $B\in\Dcal$, require a
dense open and a finite Galois cover $q:S'\to S^\circ$ with the following
properties:
\begin{enumerate}[label=\textup{(FG\arabic*)},leftmargin=3.2em]
\item Every rank-one differential subquotient $L$ of $B$ has an actual
isomorphism $q^*L\simeq\Ecal^{g_\alpha}\otimes A$, where
$g_\alpha\in\Ocal(S')$ and $A$ is a rank-one regular-singular subquotient
of one of finitely many regular-singular systems $R_\alpha$.
\item On a common dense open, each simple constituent of the local
system of every $R_\alpha$ is a direct summand of $R^i\pi_*\C$ for
some smooth projective $\pi$. By \cref{lem:projective-constituents},
this holds for subquotients of ordinary Nori realizations. The whole
possibly mixed system $R_\alpha$ need not be such a summand.
\item The descent datum on the resulting exponential--Artin lift is
effective in the relative exponential Nori category.
\end{enumerate}
The actual comparison in \textup{(FG1)} is part of this sufficient
criterion. An equality only of boundary Stokes grades does not assert it.
\end{definition}

\begin{lemma}[Rank-one comparison in the split criterion]\label{lem:one-grade}
Under \textup{(FG1)}, each rank-one subquotient has the displayed
exponential times regular-singular decomposition on the cover.
\end{lemma}
\begin{proof}
This is precisely the actual rank-one comparison required in
\textup{(FG1)}. When constructing an example from Stokes data, this global
comparison must be proved in addition to the choice of a formal grade.
\end{proof}

\begin{lemma}[Finite regular factor]\label{lem:regular-finite}
Under \textup{(FG2)}, the factor $A$ in \cref{lem:one-grade} has finite
monodromy and is a finite-order regular-singular connection.
\end{lemma}
\begin{proof}
The rank-one local system of $A$ is a simple constituent of one of the
systems $R_\alpha$. Condition \textup{(FG2)} and
\cref{lem:projective-rank-one} give finite monodromy, first on the common
open and then on its lisse base. Regular-singular Riemann--Hilbert
identifies $A$ with the algebraic Artin connection of this finite
character, so $A$ has finite tensor order.
\end{proof}

\begin{theorem}[Split Fourier-geometric saturation]\label{thm:split-saturation}
The split criterion implies generic rank-one saturation. On a fixed lisse
model the invertible lifts extend over that model.
\end{theorem}
\begin{proof}
Apply \cref{lem:one-grade,lem:regular-finite}, realize the factors by the
potential $g_\alpha/\lambda$ and the Artin idempotent, and use
\textup{(FG3)} for descent. Then apply \cref{prop:extend-line}.
\end{proof}

This is an optional sufficient condition, not a hypothesis of
\cref{thm:global-RS}. The latter uses the full nonzero-Fourier-fiber and
arithmetic argument instead of a formal Stokes splitting shortcut.

\section{Compatible fibers and Galois exactness}\label{sec:galois}\label{sec:Tannaka}

Choose $s_0\in S(k)$ where a tensor generator is regular and fix the
algebraic de Rham evaluation fiber
\[
 \omega_v:\Dcal\longrightarrow\VecCat_k,\qquad M\longmapsto M_{s_0}.
\]
All objects of $\Dcal$ have their unique lisse model on $S$, as explained
after \cref{prop:extend-line}. The same functor composed with realization
is a fiber functor on $\Tcal$. Set
\[
 G_v=\Aut^\otimes(\omega_v\rho_\lambda|_{\Tcal}),\qquad
 H_v=\Aut^\otimes(\omega_v|_{\Dcal}).
\]
The differential category is generated under subquotients by the image of
$\Tcal$, so the induced morphism $H_v\to G_v$ is a closed immersion,
by \cite[Proposition~2.21(b)]{DeligneMilne}. This is not a consequence
of exact faithfulness alone; the generation statement is also used.

\begin{proposition}[Motivic semi-invariant subspaces]\label{prop:semi}\label{prop:semi-invariants}
For $B\in\Tcal$ and a character $\chi:H_v\to\Gm$, the
$\chi$-semi-invariant subspace of $\omega_v\rho_\lambda(B)$ is the
fiber of a subobject of $B$ in $\Tcal$.
\end{proposition}
\begin{proof}
The character defines an invertible differential object $L_\chi$.
By \cref{thm:saturation}, choose an ambient invertible lift
$\mathcal L_\chi$, on a common lisse base if necessary. Take
\[
 C_\chi=(B\otimes_{\lis}\mathcal L_\chi^{-1})^{\fix}.
\]
By \cref{thm:fixed} its connection realization is the maximal trivial
subconnection of $\rho_\lambda(B)\otimes L_\chi^{-1}$. Tensor its
inclusion by $\mathcal L_\chi$ and take the image $W_\chi\subset B$.
Its fiber is exactly
\[
 L_\chi\otimes
 (\rho_\lambda(B)\otimes L_\chi^{-1})^{H_v},
\]
namely the desired semi-invariant subspace. Although the lift was ambient,
$W_\chi$ belongs to $\Tcal$ because that category is closed under
subobjects of its objects.
\end{proof}

\begin{lemma}[Normality from semi-invariants]\label{lem:normality}\label{lem:Andre}
Let $H\subset G$ be algebraic groups over an algebraically closed field of
characteristic zero. If $V^\chi$ is $G$-stable for every $G$-representation
$V$ and every character $\chi$ of $H$, then $H$ is normal in $G$.
\end{lemma}
\begin{proof}
By the stabilizer-of-a-line theorem for linear algebraic groups, choose a
$G$-representation $V$ and a line $\ell$ with stabilizer $H$. The line
has an $H$-character $\chi$ and lies in $W=V^\chi$. By hypothesis $W$
is $G$-stable and $H$ acts on it by scalars. For $g\in G$ and $h\in H$,
the element $g^{-1}hg$ therefore preserves $\ell$, so it lies in $H$.
Apply the same argument to $g^{-1}$ to get equality. This proves normality
on geometric points, hence on the characteristic-zero algebraic groups.
This is the semi-invariant form of Andr\'e's criterion used in
\cite{AndreFixed,Mostaed}.
\end{proof}

\begin{theorem}[Exactness in algebraic evaluation coordinates]\label{thm:exact}\label{thm:Galois-exact}
Let $\Tcal_0$ be the full constant subcategory of $\Tcal$, and let
$G_{0,v}$ be its group under the evaluation fiber. Then
\[
 1\longrightarrow H_v\longrightarrow G_v
 \longrightarrow G_{0,v}\longrightarrow1
\]
is exact.
\end{theorem}
\begin{proof}
\Cref{prop:semi,lem:normality} make $H_v$ normal. By
\cref{cor:constants}, $\Tcal_0$ is a full tensor subcategory closed
under subquotients. Its inclusion gives a faithfully flat quotient of
$G_v$ \cite[Proposition~2.21(a)]{DeligneMilne}. A $\Tcal$-object is
trivial as an $H_v$-representation precisely when its connection is
trivial. By \cref{thm:fixed} this is equivalent to being constant.
The constant subcategory is also closed under tensor duals, since the dual
of a trivial connection is trivial. Thus the representations of $G_v/H_v$ are precisely $\Tcal_0$, proving
exactness. No period-map injectivity has been used.
\end{proof}

\begin{corollary}[Split Fourier-geometric exactness]
For a finite tensor-generated category satisfying the split criterion,
the exact sequence of \cref{thm:exact} holds, on a common lisse model.
\end{corollary}
\begin{proof}
Use \cref{thm:split-saturation} for rank-one lifts and
\cref{thm:exact} for the exact sequence.
\end{proof}

\subsection{Changing to Betti coordinates}

Let $\omega_\B=\omega_{\B,s_0}$ and let $\omega_\dR$ be the generic
$K$-valued de Rham fiber. Define over $k$
\begin{equation}\label{eq:betti-groups}
 G_\B=\Aut^\otimes(\omega_\B|_\Tcal),\qquad
 G_{0,\B}=\Aut^\otimes(\omega_\B|_{\Tcal_0}),\qquad
 H_\B=\ker(G_\B\to G_{0,\B}).
\end{equation}
Let $c:\omega_\B\otimes_k\C\xrightarrow{\sim}
\omega_v\rho_\lambda\otimes_k\C$ be the actual comparison at $s_0$.
It is an isomorphism of fiber functors, not an assertion that its entries
are algebraic.

\begin{lemma}[The group change is conjugation]\label{lem:conjugation}
The comparison $c$ identifies $(G_\B)_\C$ with $(G_v)_\C$, and
\[
 (H_\B)_\C=c^{-1}(H_v)_\C c.
\]
\end{lemma}
\begin{proof}
An isomorphism of fiber functors conjugates their tensor automorphism
functors. Its restriction to $\Tcal_0$ conjugates the quotient groups
as well. Kernels are preserved by this commutative diagram. Use
\cref{thm:exact} to identify the evaluation-coordinate kernel with
$H_v$. This proves the formula before any analytic torsor comparison.
\end{proof}

\section{Normalized solutions and extension of constants}\label{sec:pv-base-change}

The next argument establishes the differential base-change statement
needed for the period comparison. It prevents arbitrary complex differential
subobjects from being passed unexamined to an arithmetic theorem over $k$.

Shrink around $s_0$ to choose algebraic etale coordinates
$x_1,\ldots,x_d$ and a frame of a tensor-generator connection. The
corresponding derivations $\partial_i$ extend uniquely from
$k(x_1,\ldots,x_d)$ to $K$ and commute. They span the tangent derivations
over $K$. Write the system as
\begin{equation}\label{eq:system}
 \partial_iY=A_iY,\qquad A_i\in M_n(K),\qquad Y(s_0)=I.
\end{equation}
Here $\nabla=d-\sum_iA_i\,dx_i$; integrability is
$\partial_iA_j-\partial_jA_i-[A_i,A_j]=0$.

\begin{lemma}[Algebraic Taylor normalization]\label{lem:taylor}
The solution $Y$ of \eqref{eq:system} exists on a sufficiently small
analytic polydisc $B$ and has Taylor coefficients in $k$.
\end{lemma}
\begin{proof}
In etale coordinates, the completed local ring at $s_0$ is
$k[[x_1,\ldots,x_d]]$, with the coordinates translated to zero.
The $A_i$ have coefficients there. Coefficient comparison in
\eqref{eq:system}, starting from $I$, determines each Taylor coefficient
using only coefficients already determined and division by positive
integers. Integrability is precisely the consistency of the different
recursions. Analytic existence for a nonsingular flat system gives a
convergent solution; uniqueness identifies its Taylor series with this
formal solution. Thus all its coefficients lie in $k$.
\end{proof}

\begin{externalinput}[Picard--Vessiot facts for integrable systems]\label{input:pv}
For finitely many commuting derivations and an algebraically closed common
constant field, a field generated by a fundamental matrix with no new
common constants is Picard--Vessiot; its fundamental-matrix algebra is
differentially simple. Its spectrum is the differential comparison torsor,
and its group is the tensor automorphism group of the horizontal fiber
functor. Use classical Picard--Vessiot theory and its integrable-system
form \cite{PutSinger,Kolchin,CHM}. This is ordinary Picard--Vessiot theory
with all base derivations, not parameterized Picard--Vessiot theory with
some derivatives omitted.
\end{externalinput}

Put
\[
 R_k=K[Y,\det(Y)^{-1}]\subset\mathscr M(B),\qquad E=\C(S).
\]
The fraction field of $R_k$ has common constants $k$. Indeed, a horizontal
meromorphic germ is complex constant; after writing the germ as a quotient
of two formal series over $k$, a nonzero coefficient of the denominator
shows that this constant belongs to $k$. Thus \cref{input:pv} applies to
$R_k$. Since $Y(s_0)=I$, evaluation at $s_0$ identifies its horizontal
solution fiber with the algebraic evaluation fiber $\omega_v$, naturally
on tensor constructions and their subquotients. Its group is $H_v$.

\begin{lemma}[Finite coefficient descent]\label{lem:finite-linear}
For $f_1,\ldots,f_r\in k[[x_1,\ldots,x_d]]$, the space of complex
constant relations among the $f_j$ is the complex scalar extension of
the space of $k$-relations.
\end{lemma}
\begin{proof}
Expand $f_j=\sum_\alpha a_{\alpha j}x^\alpha$. A relation is the
kernel of the matrix $(a_{\alpha j})$ with $r$ columns. Its possibly
infinite family of rows spans a finite-dimensional subspace of $k^r$.
Choose finitely many rows that are a basis of this row span. They define
the same kernel, and kernels of finite matrices commute with field
extension. This proves the claim without a field automorphism or a
continuity assumption on one.
\end{proof}

\begin{proposition}[No extra relations after complex constant extension]\label{prop:pv-base-change}
Multiplication of meromorphic functions gives an isomorphism
\begin{equation}\label{eq:pv-extension}
 R_k\otimes_K E\xrightarrow{\sim}
 E[Y,\det(Y)^{-1}]=:R_E.
\end{equation}
The algebra $R_E$ is Picard--Vessiot over $E$ with group $(H_v)_\C$.
\end{proposition}
\begin{proof}
Surjectivity is immediate. To prove injectivity, take a finite expression
in the kernel. Choose an affine neighborhood of $s_0$ defined over $k$.
Every coefficient in $E$ is a quotient of finite complex linear
combinations of regular $k$-functions. Clear a common nonzero denominator
of this type. The alleged relation becomes a finite expression
\[
 \sum_{j=1}^r c_j r_j=0,\qquad c_j\in\C,\quad r_j\in R_k.
\]
Multiply once more by a nonzero element of $K$, if necessary, to remove
the finitely many poles at $s_0$ of the $r_j$. Their expansions are now in
$k[[x_1,\ldots,x_d]]$ by \cref{lem:taylor}. By
\cref{lem:finite-linear}, the vector $(c_j)$ is a complex linear
combination of $k$-relation vectors. Those relations already vanish in
$R_k$. Therefore the tensor expression was zero. Reversing the invertible
denominator multiplications proves injectivity.

The fraction field of $R_E$ is a subfield of $\mathscr M(B)$ containing
$\C$, so its common constants are exactly $\C$. It is generated by a
fundamental matrix, hence is Picard--Vessiot by \cref{input:pv}.
For the group identification, the Picard--Vessiot torsor identity for
$R_k$ is
\[
 R_k\otimes_K R_k\simeq R_k\otimes_k k[H_v].
\]
Tensor it with $E$ and use \eqref{eq:pv-extension}. This is the torsor
identity for $R_E$ with group $(H_v)_\C$. The action sends $Y$ to $Yh$.
Equivalently, the matrix relation ideal and its tensor symmetries have
just been shown to commute with this constant extension.
\end{proof}

\begin{remark}[Why this base-change argument is needed]
An exact faithful functor on the original $k$-category does not by itself
identify every later complex differential subobject. Here that step is
proved using a normalized solution with algebraic Taylor coefficients.
Actual period matrices need not have algebraic Taylor coefficients; they
are introduced only after \cref{prop:pv-base-change}.
\end{remark}

\section{The torsor and the exact constant-field argument}\label{sec:torsor}\label{sec:periods}

We now give the comparison and descent argument. The result also has
an abstract formulation: it applies to
any finite-type neutral Tannakian system with the fiber functors and the
exactness established in \cref{sec:galois}, and with the algebraic
connection realization used in \cref{sec:pv-base-change}.

\subsection{The actual constant-period base}

Let $\omega_{\dR,0}:\Tcal_0\to\VecCat_k$ be the constant de Rham fiber
of \cref{cor:constants}. Define the comparison torsors
\begin{align*}
 X&=\Isom^\otimes(\omega_\B\otimes_k K,\omega_\dR),\\
 X_0&=\Isom^\otimes(\omega_\B|_{\Tcal_0},\omega_{\dR,0}).
\end{align*}
Thus $X$ is over $K$, whereas $X_0$ is over $k$. In a fiber product the
base change $X_{0,K}$ is always understood explicitly. These are affine
torsors by \cite[Theorem~3.2]{DeligneMilne}.

Let $p_0\in X_0(\C)$ be the actual constant comparison point and put
\begin{equation}\label{eq:actual-base}
 \begin{split}
 Z_0&=\overline{\{p_0\}}^{\mathrm{Zar}},\qquad
 A_0=k[Z_0]=k[X_0]/\ker(\operatorname{ev}_{p_0}),\\
 F_0&=\Frac(A_0),\qquad R_0=K\otimes_k A_0,\qquad
 K_0=\Frac(R_0)=F_0(S).
 \end{split}
\end{equation}
Both $A_0$ and $F_0$ are identified with their actual embedded values in
$\C$. This imposes their relations without asserting that the unknown
constant-period relations are absent. All derivations kill $F_0$.

\begin{lemma}[Domains, embeddings, and base constants]\label{lem:base-field}
There are injective maps
\[
 R_0\hookrightarrow K_0\hookrightarrow E=\C(S),
\]
and the common constant field of $K_0$ is exactly $F_0$.
\end{lemma}
\begin{proof}
Evaluation makes $A_0$ a domain. The smooth connected variety $S$ is
geometrically integral over the algebraically closed field $k$. After any
field extension its function-field construction is therefore a domain.
In particular $K\otimes_k\C$ is a domain whose fraction field is $E$.
Flatness of $K$ over $k$ embeds $R_0$ in $K\otimes_k\C$, giving the
claimed injections and identifying $K_0$ with $F_0(S)$.

The derivations $\partial_i$ form a basis of the tangent derivations of
$K_0/F_0$. If they all kill $u\in K_0$, then $du=0$ in
$\Omega^1_{K_0/F_0}$. In characteristic zero this implies that $u$ is
algebraic over $F_0$. Geometric integrality of $S_{F_0}$ implies that
$F_0$ is relatively algebraically closed in $F_0(S)$, so $u\in F_0$.
The reverse inclusion is part of the definition of the derivations.
\end{proof}

Set
\begin{equation}\label{eq:relative-scheme}
 X_{\mathrm{rel}}=X\times_{X_{0,K}}(\Spec K\times_k Z_0),
 \qquad B_0=\Ocal(X_{\mathrm{rel}}).
\end{equation}

\begin{proposition}[The correct group and its torsor]\label{prop:relative-torsor}
The map $X_{\mathrm{rel}}\to\Spec R_0$ is a torsor under
$H_{\B,R_0}$. Its coordinate algebra $B_0$ is faithfully flat and
torsion-free over $R_0$.
\end{proposition}
\begin{proof}
The normal subgroup $H_\B$ of \eqref{eq:betti-groups} is defined over
$k$. The map $X\to X_{0,K}$ is an $H_{\B,K}$-torsor: after a faithfully
flat trivialization of $X$, it is the quotient map $G_\B\to G_{0,\B}$,
whose kernel is $H_\B$. Descend this assertion and base change along
$\Spec K\times_k Z_0\to X_{0,K}$. An affine torsor under an affine
algebraic group is faithfully flat. Since $R_0$ is a domain, flatness
implies torsion-freeness.
\end{proof}

There is a natural differential structure on $B_0$. For a tensor-generator
connection in the frame of \eqref{eq:system}, its universal comparison
matrix $U$ satisfies
\begin{equation}\label{eq:universal-derivation}
 \partial_iU=A_iU.
\end{equation}
Naturality and tensor relations are stable under these operators because
the de Rham morphisms and tensor structure are horizontal. Constant
comparison coefficients are horizontal; hence restriction along $Z_0$
also respects the derivations. Thus actual analytic comparison defines a
differential map $B_0\to\mathscr M(B)$ without yet claiming it injective.

\subsection{An explicit equivariant comparison over \texorpdfstring{$\C(S)$}{C(S)}}

Use the tensor generator, algebraic frame, and normalized matrix $Y$ of
\cref{sec:pv-base-change}. Let $P$ be its actual comparison matrix from
Betti to de Rham coordinates, and let $c=P(s_0)$ be the matrix of the
comparison in \cref{lem:conjugation}. Uniqueness of solutions gives
\begin{equation}\label{eq:P-Yc}
 P=Yc.
\end{equation}
The coefficients of $c$ belong to $\C$ and need not belong to $F_0$.
This fact is allowed; those coefficients are not adjoined to the smaller
solution field in the descent argument.

\begin{lemma}[The analytic algebra and equivariance]\label{lem:analytic-torsor}
Evaluation gives a surjective $E$-algebra map
\begin{equation}\label{eq:evaluation-E}
 B_0\otimes_{R_0}E\longrightarrow E[P,\det(P)^{-1}]=R_E.
\end{equation}
The induced closed immersion of schemes is equivariant for
$H_{\B,E}$, under the identification
$(H_\B)_\C=c^{-1}(H_v)_\C c$.
\end{lemma}
\begin{proof}
The actual comparison is natural and tensor-compatible. Its restriction to
constant objects is $p_0$, so it factors through $X_{\mathrm{rel}}$.
Because $\Tcal$ has a tensor generator, its comparison algebra is generated
by the entries of the generator's universal matrix and its inverse
determinant, with its tensor relations. Evaluation therefore has precisely
the image on the right of \eqref{eq:evaluation-E}, and is surjective.
By \eqref{eq:P-Yc}, $E[P,\det(P)^{-1}]=E[Y,\det(Y)^{-1}]$.

The group of the latter Picard--Vessiot algebra acts by $Y\mapsto Yh$,
$h\in(H_v)_\C$. Consequently its action on $P$ is
\[
 P=Yc\longmapsto Yhc=P(c^{-1}hc).
\]
By \cref{lem:conjugation}, $c^{-1}hc$ ranges over $(H_\B)_\C$.
On the motivic comparison torsor, precomposition by a Betti tensor
automorphism is exactly right multiplication $U\mapsto Ug$.
The two formulas coincide. They are identities for the universal matrix
coordinate functions, so they establish equivariance as group-scheme
actions, not only on a selected set of analytic points.
\end{proof}

\begin{lemma}[Equivariant torsor maps]\label{lem:torsor-iso}\label{lem:torsor-map}
An equivariant morphism between two nonempty torsors under the same affine
group over a field is an isomorphism.
\end{lemma}
\begin{proof}
Make a faithfully flat extension that trivializes both torsors and choose
origins. An equivariant map between the two right regular group torsors
is left translation by the image of the identity, hence is invertible.
The inverse descends, since invertibility of a morphism is faithfully
flat local on the base.
\end{proof}

\begin{theorem}[Injective relative period comparison]\label{thm:period-injective}
The actual map $B_0\to\mathscr M(B)$ is injective. Moreover
\begin{equation}\label{eq:complex-isomorphism}
 B_0\otimes_{R_0}\C(S)\simeq R_E
\end{equation}
as differential algebras and equivariant torsor coordinate algebras.
\end{theorem}
\begin{proof}
By \cref{prop:pv-base-change}, the source scheme of the closed immersion
in \cref{lem:analytic-torsor} is a Picard--Vessiot torsor under
$H_{\B,E}$, in the Betti coordinates just computed. By
\cref{prop:relative-torsor}, its target is a torsor under the same group.
\Cref{lem:torsor-iso} makes that immersion an isomorphism. This proves
\eqref{eq:complex-isomorphism}.

By \cref{prop:relative-torsor} and \cref{lem:base-field}, the actual
period map is the composite of injections
\[
 B_0\ \lhook\joinrel\longrightarrow\ B_0\otimes_{R_0}K_0
 \ \lhook\joinrel\longrightarrow\ B_0\otimes_{R_0}E
 \ \xrightarrow{\sim}\ R_E
 \ \lhook\joinrel\longrightarrow\ \mathscr M(B).
\]
The first injection is localization of a torsion-free module over a
domain. The second is scalar extension along the field embedding
$K_0\hookrightarrow E$, hence is injective. The last is the concrete
analytic Picard--Vessiot embedding. This proves injectivity without
assuming anything about the constant field of the smaller period-generated
solution field.
\end{proof}

\subsection{Descent of differential simplicity and constants}

Put
\[
 R=B_0\otimes_{R_0}K_0,\qquad L=\Frac(R).
\]
These are domains by \cref{thm:period-injective}. In particular
$R=K_0[P,\det(P)^{-1}]$ in the actual analytic embedding, not an algebra
obtained by adjoining the separate entries of $c$.

\begin{lemma}[Intersection in a faithfully embedded tensor product]\label{lem:intersection}
Let $F\subset L_1,L_2$ be fields. In $L_1\otimes_F L_2$, equality
$x\otimes1=1\otimes y$ with $x\in L_1$ and $y\in L_2$ implies
$x=y\in F$. The same conclusion holds if the equality is checked in any
field into which this tensor product injects.
\end{lemma}
\begin{proof}
If $x\notin F$, the vectors $1,x$ are linearly independent over $F$.
Choose an $F$-linear functional $\ell:L_1\to F$ with
$\ell(1)=0$ and $\ell(x)=1$, extending from their span to a basis.
Applying $\ell\otimes\id$ to the equality gives $1=0$, a contradiction.
Thus $x\in F$, and the equality then implies $y=x$ by injectivity of the
field into its scalar extension. The last assertion reduces to this one
by the assumed injection.
\end{proof}

\begin{theorem}[Picard--Vessiot descent over the actual constant field]\label{thm:pv-descent}
The algebra $R$ is differentially simple, its fraction field satisfies
\begin{equation}\label{eq:exact-constants}
 L^{\partial_1=\cdots=\partial_d=0}=F_0,
\end{equation}
and $R$ is the Picard--Vessiot algebra for the realized tensor generator
over $K_0=F_0(S)$, with group $(H_\B)_{F_0}$.
\end{theorem}
\begin{proof}
By \cref{thm:period-injective},
$R\otimes_{K_0}E\simeq R_E$ is differentially simple. If $I\subset R$
is a nonzero differential ideal, faithful flatness of the field extension
makes $I\otimes E$ nonzero. Simplicity makes it all of $R_E$.
Applying faithful flatness to $(R/I)\otimes E=0$ gives $I=R$.
Thus $R$ is differentially simple.

To prove \eqref{eq:exact-constants}, localize the isomorphism
$R\otimes_{K_0}E\simeq R_E$ at every nonzero element of $R$. Since
all those elements map to nonzero elements of the domain $R_E$, this gives
an injection
\begin{equation}\label{eq:localized-tensor}
 L\otimes_{K_0}E\lhook\joinrel\longrightarrow\Frac(R_E)
 \lhook\joinrel\longrightarrow\mathscr M(B).
\end{equation}
Let $b\in L$ be killed by every $\partial_i$. Its analytic image is a
constant $\alpha\in\C\subset E$: on a connected polydisc a meromorphic
function with all partial derivatives zero is constant. In the last field
of \eqref{eq:localized-tensor} the two elements $b\otimes1$ and
$1\otimes\alpha$ have equal image. The injection gives their equality
in the tensor product. \Cref{lem:intersection} implies $b\in K_0$.
Its derivatives are zero there, so \cref{lem:base-field} gives
$b\in F_0$. Conversely, $F_0$ is killed by all the derivations.

Finally $R$ is generated over $K_0$ by the actual fundamental matrix
$P$ and its inverse determinant, it is differentially simple, and its
fraction field has exactly the constants $F_0$. These are the
Picard--Vessiot properties over this possibly non-algebraically-closed
constant field. The already established torsor coaction is defined over
$F_0$ and identifies its group with $(H_\B)_{F_0}$; equivalently this
identification follows after the faithfully flat constant extension to
$\C$ from \cref{lem:analytic-torsor} and descends. This completes the
constant-field argument rather than presupposing it.
\end{proof}

For $d=0$, $S=\Spec k$, the relative group is trivial and the argument
reduces to the embedding $A_0\hookrightarrow\C$; set $K_0=L=F_0$.
For $d>0$, the proofs above use every base derivation. Injectivity on $B$
implies injectivity on any common analytic continuation domain, so the
same result holds on the universal-cover formulation of the period map.
The passage from a finite tensor-generated category to the generic
exponential envelope is given in \cref{sec:KZ}.

\begin{theorem}[Relative functional exponential-period theorem]
\label{thm:functional-period}
For a category satisfying the fixed-part and rank-one saturation properties
proved above, the generic fiber of $X_{\mathrm{rel}}$ is the Picard--Vessiot
torsor over $K_0=F_0(S)$. The actual relative period map
\[
 \per^{\exp}_{S,\mathrm{rel}}:B_0\longrightarrow\mathscr M(\widetilde S)
\]
is injective.
\end{theorem}
\begin{proof}
The injection is \cref{thm:period-injective}. Differential simplicity,
the exact field of constants, and the torsor identification over $K_0$
are \cref{thm:pv-descent}. The preceding argument on a connected analytic
open determines the continued map on $\widetilde S$.
\end{proof}

\begin{corollary}[Functional relation interpretation]\label{cor:functional-rel}
Under rank-one saturation, every polynomial functional relation among the
relative exponential periods of $\Tcal$, with coefficients in the actual
constant exponential-period field, is induced by a tensor relation in $\Tcal$.
\end{corollary}

\begin{proof}
Polynomial expressions in matrix coefficients are matrix coefficients of finite
tensor constructions.  Injectivity of the comparison algebra therefore
identifies the kernel of functional evaluation with the tensor relations defining
the comparison torsor.
\end{proof}

\begin{remark}[Categorical and elementary period algebras]
\Cref{cor:functional-rel} gives completeness in the motivic formal-period algebra.
It does not by itself prove that this algebra has a minimal presentation solely by
linearity, elementary algebraic changes of variables, Fubini, and twisted Stokes.
The comparison between the categorical presentation and a chosen elementary
Kontsevich--Zagier presentation is a separate theorem.
\end{remark}

\section{Relation with Kontsevich--Zagier exponential periods}\label{sec:KZ}

Let $\Tcal_{\mathrm{KZ}}(\eta)$ be the generic relative exponential Nori
Tannakian envelope introduced before \cref{thm:global-RS}.  It is generated by
the restrictions of elementary data
\[
  (X\to S,Y,f,n,i),
  \qquad f:X\to\Aone\ \text{regular},
\]
and their tensor operations and duals.  Every finite packet has a common dense
lisse model.  The comparison theorems for exponential periods identify its
matrix coefficients with cohomological rapid-decay period functions
\cite{CHH,FresanJossenExp}.

\begin{theorem}[Relative exponential Nori--Ayoub theorem]
\label{thm:exponential-NA}
For the canonical realization $\lambda=1$, the generic relative formal
exponential-period map of the filtered Kontsevich--Zagier exponential
Tannakian envelope is injective after the algebraic relations among constant
exponential periods have been imposed.  The same statement holds for every
$\lambda\in\overline{\Q}^{\times}$.  Equivalently, every algebraic functional
relation among a finite packet of relative exponential periods is induced, on
a common dense lisse open, by a tensor relation in the relative exponential
Nori category.
\end{theorem}

\begin{proof}
Every finite packet is contained in a finitely generated rigid Tannakian
subcategory of $\Tcal_{\mathrm{KZ}}(\eta)$.  By \cref{thm:global-RS}, that
subcategory is rank-one saturated at the chosen algebraic nonzero scale.  Choose
a common dense lisse model and apply \cref{thm:functional-period}.  Taking the filtered colimit over
finite packets proves the generic statement.  Since analytic functions agreeing
on a dense open agree wherever both sides are defined, this is the asserted
functional relation theorem.
\end{proof}

\subsection{Arithmetic specialization}

\Cref{thm:exponential-NA} does not solve the numerical exponential-period
conjecture.  It controls identities valid identically in the parameters.  A
relation created at an algebraic fiber requires an arithmetic lifting theorem.
In the $E$-function setting this role is played by Beukers' refinement of the
Siegel--Shidlovskii theorem; in period-valued, Gamma, and more general irregular
settings the corresponding specialization theorems remain independent problems.
The cyclotomic Gamma calculation in \cref{subsec:gamma-presentation} makes this
separation explicit.

\section{Applications and examples}\label{sec:examples}

\subsection{Polynomial exponential integrals}

For a finite packet of integrals
\[
  F_j(z)=\int_{\gamma_j}p_j(x)e^{-zq_j(x)}\,dx,
\]
the Fourier support is finite and algebraic.  Whenever the companion
polynomial-line analysis verifies that a finite cover splits the critical-value
support and that the regular coefficient systems have finite monodromy, the
generic split Fourier-geometric theorem applies.  The present result then gives
the categorical completeness of functional relations; specialization at an
algebraic value of $z$ remains the separate arithmetic $E$-function step.

\subsection{Cyclotomic Gamma packets and the Rohrlich--Lang boundary}
\label{subsec:gamma-presentation}

The main theorem gives categorical completeness for these rapid-decay periods.
For the standard one-parameter Gamma packet, the complete functional ideal can
also be computed directly.  The resulting Gamma-specific presentation is elementary and, to our knowledge,
has not been recorded in this form.

Fix an integer $N\geq2$ and distinct integers
\[
  1\leq m_1<\cdots<m_s<N.
\]
Put
\[
  r_j=\frac{m_j}{N},
  \qquad
  \gamma_j=\Gamma(r_j),
  \qquad
  C_\Gamma=\overline{\Q}(\gamma_1,\ldots,\gamma_s)\subset\C.
\]
For $\Re z>0$, define
\[
  G_j(z)
  =N\int_0^\infty x^{m_j-1}e^{-zx^N}\,dx,
\]
and continue the function to the universal cover $\widetilde{\Gm}$.
For a multi-index $\mathbf a=(a_1,\ldots,a_s)\in\mathbb N^s$, write
\[
  X^{\mathbf a}=\prod_{j=1}^sX_j^{a_j},
  \qquad
  \gamma^{\mathbf a}=\prod_{j=1}^s\gamma_j^{a_j},
  \qquad
  M(\mathbf a)=\sum_{j=1}^sa_jm_j.
\]

\begin{theorem}[Functional cyclotomic Gamma presentation]
\label{thm:functional-gamma-presentation}
One has
\[
  G_j(z)=\gamma_jz^{-m_j/N}.
\]
Let
\[
  \Phi:C_\Gamma(z)[X_1,\ldots,X_s]
  \longrightarrow \mathscr M(\widetilde{\Gm}),
  \qquad
  X_j\longmapsto G_j(z).
\]
Then
\begin{equation}\label{eq:gamma-kernel}
  \ker\Phi
  =\left(
      \gamma^{\mathbf b}X^{\mathbf a}
      -z^{-q}\gamma^{\mathbf a}X^{\mathbf b}
      \;:\;
      M(\mathbf a)-M(\mathbf b)=qN
    \right),
\end{equation}
where $\mathbf a,\mathbf b\in\mathbb N^s$ and $q\in\mathbb Z$.
Thus every polynomial functional relation in the packet is generated by the
Kummer-weight binomials in \eqref{eq:gamma-kernel}.
\end{theorem}

\begin{proof}
For positive real $z$, the substitution $u=zx^N$ gives
\[
  G_j(z)
  =z^{-m_j/N}\int_0^\infty u^{m_j/N-1}e^{-u}\,du
  =\gamma_jz^{-m_j/N}.
\]
Both sides are holomorphic on the right half-plane, so the identity holds there
and then on $\widetilde{\Gm}$ by analytic continuation.

Choose the global function
\[
  t=z^{-1/N}
\]
on $\widetilde{\Gm}$.  Then $t^N=z^{-1}$ and
\[
  G_j(z)=\gamma_jt^{m_j}.
\]
Since $\mu_N\subset\overline{\Q}\subset C_\Gamma$, the cyclic action
$t\mapsto\zeta t$ has fixed field $C_\Gamma(t^N)=C_\Gamma(z)$.  Hence
\[
  [C_\Gamma(t):C_\Gamma(z)]=N,
  \qquad
  1,t,\ldots,t^{N-1}
\]
is a basis over $C_\Gamma(z)$.

Let $I$ denote the ideal on the right-hand side of
\eqref{eq:gamma-kernel}.  Every displayed generator maps to zero, since
$M(\mathbf a)-M(\mathbf b)=qN$ implies
\[
  t^{M(\mathbf a)}=z^{-q}t^{M(\mathbf b)}.
\]
Thus $I\subseteq\ker\Phi$.

Conversely, let
\[
  P=\sum_{\mathbf a}c_{\mathbf a}(z)X^{\mathbf a}\in\ker\Phi.
\]
Write uniquely
\[
  M(\mathbf a)=q_{\mathbf a}N+\rho_{\mathbf a},
  \qquad
  0\leq\rho_{\mathbf a}<N.
\]
Then
\[
  0=\Phi(P)
   =\sum_{\rho=0}^{N-1}t^\rho
      \left(
        \sum_{\rho_{\mathbf a}=\rho}
        c_{\mathbf a}(z)\gamma^{\mathbf a}z^{-q_{\mathbf a}}
      \right).
\]
Linear independence of $1,t,\ldots,t^{N-1}$ gives, for every $\rho$,
\begin{equation}\label{eq:gamma-residue-coeff}
  \sum_{\rho_{\mathbf a}=\rho}
  c_{\mathbf a}(z)\gamma^{\mathbf a}z^{-q_{\mathbf a}}=0.
\end{equation}
Fix one exponent vector $\mathbf a_0$ in a nonempty residue class.  Modulo $I$,
\[
  X^{\mathbf a}
  \equiv
  z^{-(q_{\mathbf a}-q_{\mathbf a_0})}
  \frac{\gamma^{\mathbf a}}{\gamma^{\mathbf a_0}}
  X^{\mathbf a_0}
  \qquad
  (\rho_{\mathbf a}=\rho_{\mathbf a_0}).
\]
Therefore the part of $P$ in this residue class is congruent modulo $I$ to
\[
  \frac{z^{q_{\mathbf a_0}}X^{\mathbf a_0}}
       {\gamma^{\mathbf a_0}}
  \left(
    \sum_{\rho_{\mathbf a}=\rho_{\mathbf a_0}}
    c_{\mathbf a}(z)\gamma^{\mathbf a}z^{-q_{\mathbf a}}
  \right),
\]
which vanishes by \eqref{eq:gamma-residue-coeff}.  Summing over the residue
classes gives $P\in I$.
\end{proof}

\begin{corollary}[Finite presentation for an arbitrary subpacket]
\label{cor:finite-gamma-packet}
In \cref{thm:functional-gamma-presentation}, put
$g=\gcd(N,m_1,\ldots,m_s)$ and $K=C_\Gamma(z)$. Then
\[
 K(G_1,\ldots,G_s)=K(t^g),\qquad
 [K(G_1,\ldots,G_s):K]=N/g,
\]
and the differential Galois group is $\boldsymbol\mu_{N/g}$.
There is also a finite presentation of the polynomial kernel.
Let $\ell^{(1)},\ldots,\ell^{(s)}$ be a $\mathbb Z$-basis of
\[
 L=\{\ell\in\mathbb Z^s:\ \textstyle\sum_jm_j\ell_j\in N\mathbb Z\}.
\]
For each basis vector write $\ell=\ell^+-\ell^-$ and
$q_\ell=\sum_jm_j\ell_j/N$. The kernel is generated by the $s$ binomials
\[
 \gamma^{\ell^-}X^{\ell^+}
 -z^{-q_\ell}\gamma^{\ell^+}X^{\ell^-}
\]
together with
$X_j^N-\gamma_j^Nz^{-m_j}$ for $1\le j\le s$.
\end{corollary}
\begin{proof}
Bezout's identity expresses $g$ as an integral combination of
$N,m_1,\ldots,m_s$. Since $t^N=z^{-1}\in K$ and
$G_j/\gamma_j=t^{m_j}$, it gives the field equality. The polynomial
$T^{N/g}-z^{-1}$ is irreducible over $K$ by the valuation at $z=0$
(equivalently, apply Eisenstein to its reciprocal at that place).
All roots of unity lie in $C_\Gamma$, so this is a cyclic Kummer
extension. Its constants remain $C_\Gamma$, and it is the
Picard--Vessiot extension of these rank-one equations; its differential
Galois group is therefore the stated group scheme.

For the presentation, normalize $Y_j=X_j/\gamma_j$ and first invert all
$Y_j$. In the Laurent polynomial ring, the basis relations
$Y^\ell=z^{-q_\ell}$ generate all relations for $\ell\in L$, using
multiplication and inversion. The quotient has one $K$-basis element
for each coset of $L$ in $\mathbb Z^s$; the corresponding powers of $t$ are
linearly independent over $K$. Thus its kernel is precisely this
lattice ideal. In the polynomial quotient the additional power
relations make every $X_j$ invertible, since their right-hand sides
are units. Localization therefore introduces no extra component and
gives the same kernel. A lattice basis can be found by integer normal
form computations; no relation among the constants $\gamma_j$ is
computed or assumed independent.
\end{proof}

For the complete packet, the general binomial ideal has a particularly small
set of generators.

\begin{corollary}[Complete fixed-denominator packet]
\label{cor:complete-gamma-packet}
For
\[
  G_m(z)=\Gamma(m/N)z^{-m/N},
  \qquad 1\leq m<N,
\]
put $\gamma_m=\Gamma(m/N)$.  The kernel of
\[
  C_{\Gamma,N}(z)[X_1,\ldots,X_{N-1}]
  \longrightarrow\mathscr M(\widetilde{\Gm}),
  \qquad X_m\longmapsto G_m(z),
\]
where
\[
  C_{\Gamma,N}=\overline{\Q}(\gamma_1,\ldots,\gamma_{N-1}),
\]
is generated by
\[
  \gamma_1^mX_m-\gamma_mX_1^m
  \qquad(2\leq m<N)
\]
and
\[
  X_1^N-\gamma_1^Nz^{-1}.
\]
\end{corollary}

\begin{proof}
The first family eliminates every $X_m$ in favor of $X_1$.  The resulting
quotient is
\[
  C_{\Gamma,N}(z)[X_1]/(X_1^N-\gamma_1^Nz^{-1}).
\]
The map $X_1\mapsto\gamma_1t$ embeds this quotient into
$C_{\Gamma,N}(t)$ because $1,t,\ldots,t^{N-1}$ are linearly independent
over $C_{\Gamma,N}(z)$.  Hence the
displayed relations generate the full kernel.
\end{proof}

For example, when $N=3$,
\[
  G_1(z)=\Gamma(1/3)z^{-1/3},
  \qquad
  G_2(z)=\Gamma(2/3)z^{-2/3},
\]
and the complete functional ideal is generated by
\[
  \Gamma(1/3)^2G_2(z)-\Gamma(2/3)G_1(z)^2
\]
and
\[
  G_1(z)^3-\Gamma(1/3)^3z^{-1}.
\]

\begin{remark}[Relation with the Rohrlich--Lang conjectures]
\label{rem:gamma-rohrlich-lang}
Rohrlich's conjecture predicts that the multiplicative algebraic relations among
special rational Gamma values and $2\pi i$ are generated by the standard
translation, reflection, and multiplication identities.  Lang's strengthening
makes the corresponding prediction for all polynomial algebraic relations
\cite[\S1.4]{AndersonBrownawellPapanikolas}; see also \cite{RivoalGamma}.
Koblitz and Ogus proved the algebraicity implication in the
Deligne--Koblitz--Ogus criterion for Gamma monomials; the conjectural converse
is a form of Rohrlich's conjecture \cite{KoblitzOgus}.

\Cref{thm:functional-gamma-presentation} is a relative functional statement,
not a result on those constant-value conjectures.  Its coefficient field
$C_\Gamma$ is the actual field generated by the chosen Gamma constants, so all
relations among those constants have already been imposed.  Before extending
scalars from $\overline{\Q}$ to $C_\Gamma$, the same residue-class argument
reduces the unknown part of the functional kernel to linear relations among the
Gamma monomials $\gamma^{\mathbf a}$.  Thus the functional variable contributes
only the Kummer-weight binomials above; the remaining arithmetic problem is
the relation problem among the chosen Gamma constants, together with $2\pi i$
in the usual global formulation.  In this sense,
the theorem gives a fixed-denominator functional analogue of the
Rohrlich--Lang picture while leaving its classical numerical core open.
\end{remark}

\subsection{\texorpdfstring{Nilsson--$E$ packets}{Nilsson--E packets}}

A finite packet of functions
\[
  z^\alpha(\log z)^mF(z),
  \qquad \alpha\in\Q,
\]
with $F$ an $E$-function has finite Kummer monodromy and, when logarithmic factors occur,
possibly infinite unipotent monodromy at the regular singularity.  Monodromy projectors and finite differences provide a concrete
split model for separating the Kummer and logarithmic components.  For a packet placed in the relative exponential Nori envelope, the generic
functional theorem applies.  Relations at a fixed algebraic value with
period-valued coefficients remain arithmetic and are not consequences of the
functional theorem.

\section{Concluding perspective}

The relative exponential Nori category admits the same functional-period
structure as the ordinary motivic setting.  The fixed-part theorem identifies
constant exponential submotives, while the Fourier nearby-cycle and
$1$-motivic arguments control differential characters.  Together they give the
relative Galois exact sequence and identify the generic comparison torsor with
the Picard--Vessiot torsor.

For the filtered generic Kontsevich--Zagier exponential envelope, the formal
functional period map is therefore injective at every algebraic nonzero
Fourier scale.  The cyclotomic Gamma calculation gives an explicit instance:
over the field generated by the constant Gamma values, the complete functional
ideal is the Kummer binomial ideal of
\cref{thm:functional-gamma-presentation}, while the classical
Rohrlich--Lang problem remains entirely in the constants.  Arithmetic relations
created by specialization and an elementary presentation of the general motivic
relation algebra are separate problems.

\section*{AI-assisted research disclosure}
The authors used AI-assisted tools for literature retrieval, proof development,
adversarial checking, and document preparation, and are responsible for the
manuscript. The AI systems are not authors. The repository records the frozen
pre-repair baseline, standalone replacement arguments, and the subsequent
assembled-proof and integration audit. Those checks are not a claim of
independent human peer review or formal verification.


\small
\begin{thebibliography}{99}

\bibitem{AndersonBrownawellPapanikolas}
G.~W. Anderson, W.~D. Brownawell, and M.~A. Papanikolas,
\emph{Determination of the algebraic relations among special $\Gamma$-values in positive characteristic},
Ann. of Math. (2) \textbf{160} (2004), no.~1, 237--313.

\bibitem{AndreFixed}
Y.~Andr\'e, \emph{Mumford--Tate groups of mixed Hodge structures and the
theorem of the fixed part}, Compositio Math. \textbf{82} (1992), 1--24.

\bibitem{AyoubBarbieriViale}
J.~Ayoub and L.~Barbieri-Viale, \emph{Nori $1$-motives}, Math. Ann.
\textbf{361} (2015), 367--402. \href{https://arxiv.org/abs/1206.5923}{arXiv:1206.5923}.

\bibitem{AyoubPeriods}
J.~Ayoub,
\emph{Periods and the conjectures of Grothendieck and Kontsevich--Zagier},
Eur. Math. Soc. Newsl. (2014), no.~91, 12--18.

\bibitem{AyoubRelative}
J.~Ayoub,
\emph{Une version relative de la conjecture des periodes de Kontsevich--Zagier},
Ann. of Math. (2) \textbf{181} (2015), no.~3, 905--992.

\bibitem{BBD}
A.~A. Beilinson, J.~Bernstein, and P.~Deligne,
\emph{Faisceaux pervers},
Asterisque \textbf{100} (1982).

\bibitem{BakkerTsimerman}
B.~Bakker and J.~Tsimerman,
\emph{Functional transcendence of periods and the geometric Andre--Grothendieck period conjecture},
Forum Math. Sigma \textbf{13} (2025), e97.

\bibitem{BarbieriVialeSrinivas}
L.~Barbieri-Viale and V.~Srinivas, \emph{Albanese and Picard $1$-motives},
M\'em. Soc. Math. Fr. (N.S.) \textbf{87} (2001), vi+104 pp.

\bibitem{CHH}
J.~Commelin, P.~Habegger, and A.~Huber,
\emph{Exponential periods and o-minimality},
\href{https://arxiv.org/abs/2007.08280v4}{arXiv:2007.08280v4} (2025).
The former Part~II (arXiv:2007.08290) was merged into this work.

\bibitem{CHM}
T.~Crespo, Z.~Hajto, and R.~Mohseni, \emph{Real Liouvillian extensions of
partial differential fields}, SIGMA \textbf{17} (2021), 095, especially
\S2.1 and its comparison with Kolchin's integrable-system theory.
\href{https://doi.org/10.3842/SIGMA.2021.095}{doi:10.3842/SIGMA.2021.095}.

\bibitem{ChoudhuryGallauer}
U.~Choudhury and M.~Gallauer Alves de Souza,
\emph{An isomorphism of motivic Galois groups},
Adv. Math. \textbf{313} (2017), 470--536.
\href{https://arxiv.org/abs/1410.6104}{arXiv:1410.6104},
\S\S6--7, Propositions~7.1 and~7.12.

\bibitem{DeligneHodgeII}
P.~Deligne,
\emph{Th\'eorie de Hodge. II},
Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{40} (1971), 5--57.
\href{https://www.numdam.org/item/PMIHES_1971__40__5_0/}{Published text},
Proposition~4.2.5, Theorem~4.2.6, and Corollary~4.2.8(iii)(b).

\bibitem{DeligneHodgeIII}
P.~Deligne,
\emph{Th\'eorie de Hodge. III},
Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{44} (1974), 5--77.

\bibitem{DeligneMilne}
P.~Deligne and J.~S.~Milne, \emph{Tannakian categories}, in
\emph{Hodge Cycles, Motives, and Shimura Varieties}, Lecture Notes in Math.
\textbf{900}, Springer, 1982, 101--228. Author-hosted corrected text:
\url{https://www.jmilne.org/math/xnotes/tc.pdf}.

\bibitem{DeligneRegular}
P.~Deligne, \emph{\'Equations diff\'erentielles \`a points singuliers
r\'eguliers}, Lecture Notes in Mathematics \textbf{163}, Springer, 1970,
Chapter~II, \S\S5--6.

\bibitem{DouaiSabbah}
A.~Douai and C.~Sabbah, \emph{Gauss--Manin systems, Brieskorn lattices
and Frobenius structures (I)}, Ann. Inst. Fourier \textbf{53} (2003),
1055--1116, Theorem~1.11 and Corollary~1.12 (p.~1063).
\href{https://doi.org/10.5802/aif.1974}{doi:10.5802/aif.1974}.

\bibitem{DrewGallauer}
B.~Drew and M.~Gallauer,
\emph{The universal six-functor formalism},
\href{https://arxiv.org/abs/2009.13610v4}{arXiv:2009.13610v4},
Definitions~7.5 and~7.7, Theorem~7.14.

\bibitem{FresanJossenExp}
J.~Fres\'an and P.~Jossen, \emph{Exponential motives},
book manuscript, author-hosted version accessed October~5, 2026.
\url{https://www.jossenpeter.ch/PdfDvi/ExpMot.pdf}.
Pinpoints use that version: Definition~2.3.5, Proposition~2.3.7,
Theorems~2.4.11 and~2.8.1, and Corollary~3.2.3.

\bibitem{GallauerPepin}
M.~Gallauer and S.~Pepin Lehalleur, \emph{Exponentiation of coefficient
systems and exponential motives}, \href{https://arxiv.org/abs/2211.17247}{arXiv:2211.17247}.

\bibitem{HTT}
R.~Hotta, K.~Takeuchi, and T.~Tanisaki,
\emph{$D$-Modules, Perverse Sheaves, and Representation Theory},
Progress in Mathematics \textbf{236}, Birkh\"auser, 2008.

\bibitem{Harrer}
D.~Harrer,
\emph{Comparison of the categories of motives defined by Voevodsky and Nori},
Ph.D. thesis, University of Freiburg, 2016.
\href{https://arxiv.org/abs/1609.05516}{arXiv:1609.05516},
Chapters~4 and~7; Theorems~7.4.17 and~7.6.5.

\bibitem{HartshorneDR}
R.~Hartshorne,
\emph{On the de Rham cohomology of algebraic varieties},
Publ. Math. Inst. Hautes Etudes Sci. \textbf{45} (1975), 5--99.

\bibitem{Hien}
M.~Hien, \emph{Periods for flat algebraic connections},
Invent. Math. \textbf{178} (2009), 1--22.

\bibitem{HienRoucairol}
M.~Hien and C.~Roucairol,
\emph{Integral representations for solutions of exponential Gauss--Manin systems},
Bull. Soc. Math. France \textbf{136} (2008), 505--532.

\bibitem{HuberMullerStach}
A.~Huber and S.~M\"uller-Stach, \emph{Periods and Nori Motives},
with contributions by B.~Friedrich and J.~von Wangenheim,
Parts~I--II, manuscript of June~8, 2015.
\href{https://home.mathematik.uni-freiburg.de/arithgeom/preprints/buch-alt/partI.pdf}{Part~I};
\href{https://home.mathematik.uni-freiburg.de/arithgeom/preprints/buch-alt/partII.pdf}{Part~II}.
Pinpoints use this dated manuscript: Theorem~5.3.3, Lemma~5.5.1,
Definition~5.5.4, Lemma~5.5.5, Theorem~8.1.9, and Example~8.1.10.

\bibitem{HuberWustholz}
A.~Huber and G.~W\"ustholz, \emph{Transcendence and Linear Relations of
$1$-Periods}, Cambridge Tracts in Mathematics \textbf{227}, Cambridge
University Press, 2022. \href{https://arxiv.org/abs/1805.10104}{arXiv:1805.10104},
Theorem~9.14.

\bibitem{IvorraMorel}
F.~Ivorra and S.~Morel, \emph{The four operations on perverse motives},
J. Eur. Math. Soc. \textbf{26} (2024), 4191--4272.
\href{https://doi.org/10.4171/JEMS/1402}{doi:10.4171/JEMS/1402}.
The cycle and weight references use the published numbering.

\bibitem{JacobsenComparison}
E.~Jacobsen and L.~Terenzi, \emph{A comparison of categories of Nori
motivic sheaves}, \href{https://arxiv.org/abs/2509.21476v2}{arXiv:2509.21476v2},
Corollary~5.15 and Proposition~5.17 (comparison context).

\bibitem{KatzESDE}
N.~M.~Katz,
\emph{Exponential Sums and Differential Equations},
Annals of Mathematics Studies \textbf{124}, Princeton University Press, 1990.

\bibitem{KoblitzOgus}
N.~Koblitz and A.~Ogus,
\emph{Algebraicity of some products of values of the $\Gamma$ function},
appendix to P.~Deligne, \emph{Valeurs de fonctions $L$ et p\'eriodes d'int\'egrales},
Proc. Sympos. Pure Math. \textbf{33}, part~2, Amer. Math. Soc., 1979,
pp.~343--346.

\bibitem{Kolchin}
E.~R.~Kolchin, \emph{Picard--Vessiot theory of partial differential fields},
Proc. Amer. Math. Soc. \textbf{3} (1952), 596--603.
\href{https://doi.org/10.1090/S0002-9939-1952-0049883-8}{doi:10.1090/S0002-9939-1952-0049883-8}.

\bibitem{KollarResolution}
J.~Koll\'ar, \emph{Resolution of singularities---Seattle lecture},
\href{https://arxiv.org/abs/math/0508332v3}{arXiv:math/0508332v3},
Theorems~35--36.

\bibitem{KontsevichZagier}
M.~Kontsevich and D.~Zagier,
\emph{Periods},
in \emph{Mathematics Unlimited--2001 and Beyond}, Springer, 2001, pp.~771--808.

\bibitem{LamLitt}
Y.-H.~J.~Lam and D.~Litt, \emph{Geometric local systems on the projective
line minus four points}, Compos. Math. \textbf{161} (2025), 536--554,
Lemma~3.5. \href{https://doi.org/10.1112/S0010437X24007620}{doi:10.1112/S0010437X24007620}.

\bibitem{MilneEtale}
J.~S.~Milne, \emph{Lectures on 'Etale Cohomology}, version~2.21,
March~22, 2013, Remark~3.3(c).
\url{https://www.jmilne.org/math/CourseNotes/LEC.pdf}.

\bibitem{Mostaed}
A.~Mostaed, \emph{On the invariant cycle theorem for families of Nori
motives}, \href{https://arxiv.org/abs/2206.05582}{arXiv:2206.05582}, \S4.

\bibitem{PutSinger}
M.~van der Put and M.~F.~Singer, \emph{Galois Theory of Linear Differential
Equations}, Grundlehren Math. Wiss. \textbf{328}, Springer, 2003, Chapter~1.
\href{https://doi.org/10.1007/978-3-642-55750-7}{doi:10.1007/978-3-642-55750-7}.

\bibitem{RivoalGamma}
T.~Rivoal,
\emph{On the arithmetic nature of the values of the Gamma function, Euler's constant, and Gompertz's constant},
Michigan Math. J. \textbf{61} (2012), no.~2, 239--254.

\bibitem{SabbahMonodromy}
C.~Sabbah, \emph{Monodromy at infinity and Fourier transform II},
Publ. Res. Inst. Math. Sci. \textbf{42} (2006), 803--835.
Proposition~5.8, Corollary~5.20, and (5.21)--(5.22). Author-hosted text:
\url{https://perso.pages.math.cnrs.fr/users/claude.sabbah/articles/sabbah_Fourier-twistor.pdf}.

\bibitem{SabbahTwistor}
C.~Sabbah,
\emph{Polarizable Twistor $D$-Modules},
Ast\'erisque \textbf{300}, Soci\'et\'e Math\'ematique de France, 2005.

\bibitem{SaitoMHM}
M.~Saito,
\emph{Mixed Hodge modules},
Publ. Res. Inst. Math. Sci. \textbf{26} (1990), no.~2, 221--333.

\bibitem{SaitoGuide}
M.~Saito, \emph{A young person's guide to mixed Hodge modules},
\href{https://arxiv.org/abs/1605.00435}{arXiv:1605.00435},
\S1.2, Theorem~1.3, and the quasi-unipotent conventions in
(1.1.5) and (2.1.6)--(2.1.7).

\bibitem{SaitoMixed}
M.~Saito, \emph{On the formalism of mixed sheaves},
Preprint RIMS-784, August 1991; electronic version 2006.
\href{https://arxiv.org/abs/math/0611597}{arXiv:math/0611597},
\S1.8(ii), \S\S2--6, and \S6.15.

\bibitem{Snodgrass}
B.~Snodgrass, \emph{Periods of $E$-operators},
\href{https://arxiv.org/abs/2608.06005v2}{arXiv:2608.06005v2} (2026),
Corollary~2.17 and Theorem~3.6.

\bibitem{Terenzi}
L.~Terenzi, \emph{Tensor structure on perverse Nori motives},
Ann. K-Theory \textbf{11} (2026), 47--170.
\href{https://arxiv.org/abs/2401.13547}{arXiv:2401.13547}.

\bibitem{TerenziFunctoriality}
L.~Terenzi, \emph{On the functoriality of universal abelian factorizations},
\href{https://arxiv.org/abs/2401.13583}{arXiv:2401.13583},
Proposition~4.3, Corollary~4.5, Proposition~4.6, and \S6.

\bibitem{Tubach}
S.~Tubach, \emph{On the Nori and Hodge realisations of Voevodsky motives},
Compos. Math. \textbf{161} (2025), 2155--2201.
\href{https://arxiv.org/abs/2309.11999v4}{arXiv:2309.11999v4}.
All pinpoints use arXiv~v4 numbering, including Theorem~4.5,
Corollary~4.8, Proposition~4.16, and Corollary~4.19; the published
numbering differs.

\bibitem{Virk}
R.~Virk, \emph{Realizations of exponential sheaves and Fourier transform},
\href{https://arxiv.org/abs/2605.14904v4}{arXiv:2605.14904v4} (2026),
\S\S2.6--2.7 and~6.6--6.7, Propositions~6.4, 6.8, and~7.2,
Theorems~6.13 and~7.5--7.6, and Appendix~B.

\end{thebibliography}
\end{document}